\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[top=0.96in,bottom=0.96in,left=.96in,right=.96in,headheight=16pt,headsep=17pt,footskip=28pt]{geometry}
\usepackage{array,booktabs,tikz,enumitem,xcolor,fancyhdr,needspace,tabularx,ragged2e}
\usepackage[font=small,labelfont=bf,labelsep=period,hypcap=false]{caption}
\usepackage{hyperref}
\definecolor{ink}{HTML}{142F46}
\definecolor{sea}{HTML}{00685F}
\definecolor{muted}{HTML}{4C6275}
\definecolor{rust}{HTML}{983C26}
\hypersetup{colorlinks=true,linkcolor=sea,citecolor=sea,urlcolor=sea,
pdftitle={Signed Modular Nash-Williams Conjecture},pdfauthor={Amir Jafari},
pdfsubject={Signed modular Nash-Williams, group connectivity, and products of linear forms}}
\newcommand{\headtxt}[1]{\textsf{\small\color{muted}#1}}
\newtheoremstyle{result}{7pt}{5pt}{\itshape}{}{\color{ink}\bfseries}{.}{.45em}{}
\theoremstyle{result}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{conj}[thm]{Conjecture}
\newtheorem*{claim}{Claim}
\newtheorem{question}[thm]{Question}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\F}{\mathbb F}
\newcommand{\one}{\mathbf 1}

\newcommand{\tr}{\mathsf T}
\newcommand{\nuu}{\nu_{-}}
\newcommand{\ep}{\varepsilon}
\newcommand{\sect}[1]{\section{\texorpdfstring{\color{ink}#1}{#1}}}
\newcommand{\sub}[1]{\par\Needspace{3.3\baselineskip}\smallskip\noindent{\bfseries\color{sea}#1.}\enspace}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{\mbox{arXiv:#1}}}
\newcommand{\dd}[1]{\href{https://doi.org/#1}{\mbox{doi:#1}}}
\newcommand{\hexref}[1]{\href{https://hexagonmath.org/#1}{\mbox{Hexagon:#1}}}
\newcolumntype{Y}{>{\RaggedRight\arraybackslash}X}

\theoremstyle{remark}

\newcommand{\Pq}[1]{\textup{(P$_{#1}$)}}
\setlist{itemsep=1pt,topsep=3pt,leftmargin=2em}
\title{\bfseries\color{ink} Signed Modular Nash--Williams Conjecture}
\author{Amir Jafari\\[2pt]\normalsize New Uzbekistan University}
\date{}
\begin{document}
\maketitle

\begin{abstract}
We conjecture that, for odd $q$, a signed graph with $q$ edge-disjoint frame bases admits a bidirection with any compatible boundary modulo $q$.
We prove this for $q=3$ even when the packing is one edge short. Two fixed bases suffice for completion from arbitrary two-element lists after the values on all other edges have been prescribed.

It follows that every $6$-edge-connected signed graph of frustration index at least two is $\mathbb Z_3$-connected. Every $6$-edge-connected flow-admissible signed graph has a nowhere-zero integer $3$-flow. At edge-connectivity five we obtain the latter conclusion for graphs with at most twelve vertices of odd degree. No computation is needed for at most six such vertices.

We give a sharp bound on the magnitudes needed to lift a specified modular flow to an integer flow with the same residues. An exact cut criterion for prescribed boundaries and intervals yields applications to integer $5$- and $6$-flows. We also prove that two disjoint frame bases suffice for $\mathbb Z_5$-connectivity. If the graph is also bridgeless and has no five pairwise anticomplete negative cycles, it has a nowhere-zero integer $5$-flow. For general odd $q$ the conjecture holds if no three negative cycles are pairwise anticomplete.
\end{abstract}

\sect{Introduction}\label{sec:intro}
An orientation of a graph assigns each edge to its tail. The outdegrees therefore sum to $|E|$. The modular Nash--Williams theorem~\cite[Theorem~8]{J} says that if the graph contains $q$ edge-disjoint spanning trees, this single constraint suffices to prescribe all outdegrees modulo $q$. The more general theorem in~\cite[Theorem~1]{J} also controls directed cuts and includes the orientation theorem of Nash--Williams~\cite{NW60}.

For odd $q$ one can equivalently prescribe the net outflow
$d^+(v)-d^-(v)=2d^+(v)-d(v)$ at every vertex. This formulation extends to signed graphs, where the ends of an edge may both point out or both point in. The spanning trees then give way to bases of the signed incidence matrix. We study two questions. When can a prescribed modular boundary be realized by orienting the edges? Once a modular solution has been chosen, how large must its values be to satisfy the equations over the integers?

\sub{The orientation problem}
A signed graph $G=(V,E,\sigma)$ is a finite multigraph with signs $\sigma(e)\in\{1,-1\}$. A link joins distinct vertices and a loop has both ends at the same vertex. A \emph{bidirection} directs the two ends of a positive edge oppositely, one out and one in, and the two ends of a negative edge alike. Ordinary graphs have all signs positive.

Fix a reference bidirection. In its incidence matrix $B\in\Z^{V\times E}$ an outgoing end contributes $+1$ and an incoming end $-1$. Up to sign the column $b_e$ is $e_u-e_v$ for a positive link $uv$, $e_u+e_v$ for a negative link, $2e_u$ for a negative loop at $u$, and zero for a positive loop. Here $e_v$ is the unit vector at $v$. Reversing an edge negates its column, so the possible boundaries are $Bs$ with $s\in\{1,-1\}^E$.

Write $\Z_q=\Z/q\Z$ and $\F_p=\Z_p$ for a prime $p$. A boundary $\beta\in\Z_q^V$ is \emph{compatible} if it belongs to the image of $B$ over $\Z_q$. Let $r(A)$ be the real rank of the columns indexed by $A\subseteq E$ and put $r=r(E)$. The column matroid is the \emph{frame matroid}~\cite{Za}. Its bases, called \emph{frame bases}, are the sets of $r$ independent columns. In a connected ordinary graph these are the spanning trees.

\begin{conj}[Signed modular Nash--Williams]\label{conj}
Let $q\ge3$ be odd. If $G$ contains $q$ edge-disjoint frame bases, then for every compatible boundary $\beta$ there is an $s\in\{1,-1\}^E$ with $Bs\equiv\beta\pmod q$.
\end{conj}
The restriction to odd moduli is necessary. For even $q$ all signs agree modulo two, so $q$ positive parallel links on two vertices cannot realize the compatible boundary $(1,-1)$.

By matroid union~\cite{E}, the packing condition is $|E\setminus A|\ge q(r-r(A))$ for all $A\subseteq E$. We will also use its relaxation by one edge,
\begin{equation*}
                 |E\setminus A|\ge q(r-r(A))-1\qquad(A\subseteq E). \tag{P$_q$}
\end{equation*}
Equivalently, $G$ has $q$ disjoint independent sets of total size at least $qr-1$. Our main theorem selects the edges on which the boundary equations will be solved before any of the data are specified.

\begin{thm}[Ternary completion]\label{t:snw}
Suppose $G$ satisfies \Pq3. There are two disjoint frame bases whose union $J$ has the following \emph{completion property}. For every compatible $\beta\in\F_3^V$, every assignment $x^0\in\F_3^{E\setminus J}$ and every choice of two-element sets $L_e\subseteq\F_3$ for $e\in J$, there is an $x\in\F_3^E$ with
\[
        Bx=\beta,\qquad x_e=x^0_e\ \ (e\notin J),\qquad x_e\in L_e\ \ (e\in J).
\]
\end{thm}

Taking signs everywhere proves Conjecture~\ref{conj} for $q=3$. With three disjoint bases one may first delete any specified edge and still have \Pq3 with unchanged rank. Thus $J$ can avoid that edge. For connected ordinary graphs the one-edge relaxation already gives an orientation by the density bound of~\cite[Theorem~14]{J}. The additional conclusion here is completion on two \emph{fixed} trees, regardless of the choices elsewhere.

The allowance of one edge is sharp. Take a negative loop at each of two vertices and join them by two links of opposite signs. Over $\F_3$ the columns are, up to sign, $e_1,e_2,e_1-e_2,e_1+e_2$. Two disjoint bases give $|E\setminus A|\ge2(r-r(A))\ge3(r-r(A))-2$. Yet the links contribute a nonzero multiple of one unit vector, while the loops contribute in both coordinates. Even the zero boundary is impossible.

\sub{Switching and compatibility}
A cycle is \emph{negative} if its edge signs have product $-1$. Cycles include loops and pairs of parallel links. A graph is \emph{balanced} if it has no negative cycle. Switching at $v$ negates row $v$ of $B$, thus reversing the signs of the incident links and the boundary coordinate at $v$. This preserves cycle signs and ranks.

In each component of $(V,A)$ switch a spanning tree positive. Its columns generate the integer vectors of sum zero on the component. In a balanced component all remaining edges are now positive. In an unbalanced one a negative edge supplies a column of sum $\pm2$. Consequently
\begin{equation}\label{rank}
                    r(A)=|V|-b(A),
\end{equation}
where $b(A)$ counts balanced components, including isolated vertices. The same formula holds over every field of odd characteristic. For odd $q$, including composite $q$, compatibility amounts to zero sum in the switched coordinates on each balanced component. On a connected unbalanced graph every boundary is compatible. In auxiliary systems we also allow \emph{half-edges}, with column $\pm e_v$. A component containing one has full row rank and imposes no boundary constraint. Half-edges lie on no cycle.

The \emph{frustration index} $\ep(G)$ is the minimum number of negative edges after switching, equivalently the minimum number of edges whose deletion makes $G$ balanced. We call $G$ \emph{$t$-unbalanced} if $\ep(G)\ge t$. We write $\lambda(G)$ for edge-connectivity, abbreviating these parameters to $\ep$ and $\lambda$.

\sub{Boundaries and flows}
For a finite abelian group $\Gamma$, a graph is \emph{$\Gamma$-connected} if every boundary in the image of $B:\Gamma^E\to\Gamma^V$ is realized with nonzero entries. This gives the ordinary zero-sum convention~\cite{JLPT}. In a connected unbalanced graph the total must belong to $2\Gamma$, and the tree argument proves sufficiency for compatibility, in agreement with~\cite[Definition~1.1]{LLMZ}. We call realization of every compatible boundary by signs \emph{strong $\Z_q$-connectivity}. The two notions agree at $q=3$.

A modular $k$-flow satisfies $Bx=0$ over $\Z_k$. An integer $k$-flow satisfies $Bx=0$ over $\Z$ and $|x_e|<k$ on every edge. A flow is \emph{nowhere-zero} if every entry is nonzero. A signed graph is \emph{flow-admissible} if it has a nowhere-zero integer $k$-flow for some $k$.

Li, Luo, Ma and Zhang~\cite[Conjecture~4.10]{LLMZ} conjectured $\Z_3$-connectivity for $5$-edge-connected $2$-unbalanced signed graphs. They proved it at connectivity eleven, and at six for frustration two or three~\cite[Corollary~4.8 and Theorem~4.9]{LLMZ}. The general bound eight follows from~\cite[Theorem~23]{J}. Wang, Lu and Miao~\cite{WLM} proved the conjecture for independence number at most two. The ordinary counterpart is due to Jaeger, Linial, Payan and Tarsi~\cite{JLPT}, with the six-edge case proved by Lov\'asz, Thomassen, Wu and Zhang~\cite{LTWZ}.

\begin{thm}\label{t:headline}
Every $6$-edge-connected $2$-unbalanced signed graph is $\Z_3$-connected. Every $6$-edge-connected flow-admissible signed graph has a nowhere-zero integer $3$-flow.
\end{thm}

The flow assertion improves the bound eight of Wu, Ye, Zang and Zhang~\cite{WYZZ}. The first version of this paper, posted on 20 December 2026 as \hexref{2612.05082v1}, contains Theorems~\ref{t:snw} and~\ref{t:headline}. Lu, Tian and Wu~\cite{LTW} independently proved the flow assertion by splitting off edges and extending orientations.

At connectivity five, Corollary~\ref{fivecut} gives both conclusions under their respective hypotheses if at most three pairwise disjoint balanced vertex sets have five edges leaving them. For the zero boundary we also obtain a result with no restriction on the arrangement of five-edge cuts. Theorem~\ref{t:odd} proves the conjecture of Wu, Ye, Zang and Zhang~\cite{WYZZ} for graphs with at most twelve vertices of odd degree, regardless of the total number of vertices. The key is to avoid splittings that leave exactly one negative edge after switching. Only the final check on $5$-regular graphs of orders eight, ten and twelve requires computation.

\sub{Lifting with fixed residues}
Tutte's theorem~\cite{T} lifts a nowhere-zero modular $k$-flow on an ordinary graph to an integer $k$-flow with the same residues. In a signed graph even a nowhere-zero modular $3$-flow need not give a nowhere-zero integer $4$-flow~\cite{D}. We determine the worst-case magnitude required for a \emph{specified} modular flow.

For integral representatives $\hat\varphi$ of a modular $k$-flow $\varphi$, the \emph{parity condition} requires $\sum_v(B\hat\varphi)_v/k$ to be even. It is independent of the representatives and automatic for odd $k$. A cut is \emph{doubly unbalanced} if both shores induce unbalanced subgraphs. Let $\lambda_e$ be the least size of such a cut containing $e$, or $\infty$ if there is none.

\begin{thm}[Congruent lifts]\label{t:lift}
Let $k\ge3$ and let $\varphi$ be a nowhere-zero modular $k$-flow on a connected signed graph $G$. If $\varphi$ satisfies the parity condition, there is an integer flow $x\equiv\varphi\pmod k$ with
\[
  0<|x_e|\le M_k(\lambda_e),\qquad
  M_k(j)=\begin{cases}
     k-1+\lceil(k-1)/j\rceil & 1\le j\le k-2,\\
     k-1 & k-1\le j\le\infty .
  \end{cases}
\]
For every positive integer $\lambda$, the least uniform bound on $\max_e|x_e|$ over all such instances with $\lambda(G)\ge\lambda$ is $M_k(\lambda)$.
\end{thm}
In particular, connectivity $k-1$ suffices for a congruent integer $k$-flow. On balanced graphs all the local parameters are infinite, recovering Tutte's theorem.

\sub{Methods and further results}
Section~\ref{s:core} finds a nonzero coefficient of a product of ternary linear forms. The same coefficient certifies completion for every boundary and every list assignment. The induction deletes a row of support at most five. Restoring it may require exchanging a chosen factor with an unused column, which is why the induction also controls the unused columns. Section~\ref{sec:cuts} translates the packing inequalities into cut conditions.

For the lifting problem, Section~\ref{sec:lift} uses Lov\'asz's factor theorem to characterize feasibility with arbitrary intervals and an integer boundary. A failed lift produces disjoint unbalanced sets. Their cut costs have prescribed parity, a fact used both in the sharp bound and in comparing unit multiples of a flow.

Two vertex sets are \emph{anticomplete} if they are disjoint with no link between them. Write $\nuu(G)$ for the maximum number of negative cycles with pairwise anticomplete vertex sets. Section~\ref{s:two} proves $\Z_5$-connectivity from two disjoint frame bases and answers the question of Li, Luo, Ma and Zhang~\cite{LLMZ} for $4$-edge-connected $2$-unbalanced graphs. For bridgeless graphs with $\nuu\le4$ the lifting argument also preserves the residues of every nowhere-zero modular $5$-flow.

Sections~\ref{bouchet} and~\ref{families} construct liftable modular $6$-flows on cubic expansions with arbitrarily many anticomplete negative triangles. The argument is independent of the announced proof of Bouchet's conjecture by Han, Li, Lu and Luo~\cite{HLLL6}.

Finally, Section~\ref{more} returns to realization by signs. It proves Conjecture~\ref{conj} when $\nuu\le2$ and gives further sufficient conditions using partitions and fractional packings. For example, when $\lambda\ge11$ and $\ep\ge4$, signs suffice for every boundary modulo five if either $\ep\le9$ or $\nuu\le4$ (Corollary~\ref{c:oddHigh}).

\sect{The ternary coefficient}\label{s:core}
By \eqref{rank}, $B$ has rank $r$ over $\F_3$.
Choose $r$ linearly independent rows, called the \emph{selected rows}.
Restriction to them is injective on the column space, since every other row is a linear combination of them.
It identifies the column space with $\F_3^r$ without enlarging column supports.
Here the \emph{support} of a column is the set of its nonzero coordinates.

All ranks and spans in this section are over $\F_3$.
We use lists of labelled columns, so equal columns in different positions are distinct elements.
We write $\langle A\rangle$ for the span of a list $A$, $l_b(z)=b^\tr z=\sum_i b_i z_i$ for the linear form of a column $b$, and $[m]P$ for the coefficient of the monomial $m$ in $P$.

For a list of $2r$ columns $J$, define
\begin{equation}\label{e:topcoef}
        C_r(J)=[z_1^2\cdots z_r^2]\prod_{b\in J}l_b(z).
\end{equation}
We call $C_r(J)$ the \emph{top coefficient} of $J$, with $C_0(\varnothing)=1$.
Its nonvanishing is invariant under invertible changes of row coordinates.
Indeed, $(\sum_i c_i z_i)^3=\sum_i c_i^3z_i^3$ in characteristic three, so linear substitutions preserve the ideal $I=(z_1^3,\ldots,z_r^3)$.
The degree-$2r$ part of $\F_3[z_1,\ldots,z_r]/I$ has the single basis monomial $z_1^2\cdots z_r^2$.
An invertible substitution acts on this space by a nonzero scalar.
Negating any column also preserves nonvanishing.

The next lemma explains why a single coefficient works for all lists and compatible targets.

\begin{lem}[From the coefficient to lists]\label{l:lists}
Let $J\subseteq E$ have size $2r$. If $C_r(J)\ne0$ in the selected rows, then $J$ has the completion property of Theorem~\ref{t:snw}.
\end{lem}
\begin{proof}
Fix $\beta$, $x^0$ and the lists $L_e$ as in Theorem~\ref{t:snw}. In the selected rows put
\[
  \beta'=\beta-\sum_{e\notin J}x_e^0 b_e,\qquad
  u_i=\sum_{e\in J}B_{ie}x_e\quad(1\le i\le r).
\]
Since $1-y^2$ is one at zero and zero at both nonzero elements of $\F_3$, the indicator of the equations $u_i=\beta'_i$ on $\F_3^J$ is
\[
                P(x)=\prod_{i=1}^r \bigl(1-(u_i-\beta'_i)^2\bigr).
\]
Only $(-1)^r\prod_i u_i^2$ can contribute in degree $2r$. In particular,
\[
       \left[\prod_{e\in J}x_e\right]P=(-1)^r2^r\,C_r(J)\ne0 .
\]
Both coefficients sum over assignments of two columns to each row. In $\prod_i u_i^2$ each assignment occurs in two orders in each row, giving the factor $2^r$.

Multilinear interpolation on the grid $\prod_{e\in J}L_e$ preserves this coefficient. Indeed, reducing a square modulo $\prod_{c\in L_e}(x_e-c)$ lowers total degree, and $P$ has degree at most $|J|$. Thus some grid point has $P=1$, as in the Combinatorial Nullstellensatz~\cite{Alon}. Compatibility makes the selected equations sufficient.

In particular, when all $L_e=\{1,-1\}$, the interpolation formula reads
\[
 \sum_{\substack{x\in\{1,-1\}^J\\B_Jx=\beta'}}\ \prod_{e\in J}x_e=C_r(J)\quad\text{in }\F_3,
\]
where $B_J$ uses the selected rows. The denominator at $x$ is $\prod_e(2x_e)$, and $2^{2r}=(-2)^r=1$ in $\F_3$. Thus the signed count of completions is independent of the target.
\end{proof}

\sub{The induction statement}
Define the \emph{deficiency} of a list $A$ by $\partial(A)=3r(A)-|A|$, including $\partial(\varnothing)=0$.
A list $D$ is \emph{sparse} if every sublist has nonnegative deficiency and \emph{strictly sparse} if every nonempty sublist has positive deficiency.
A nonempty sublist of deficiency zero is \emph{tight}.
The main step concerns strictly sparse lists of deficiency one.
\begin{thm}[Independent unused columns]\label{t:strong}
Let $D$ be a list in $\F_3^n$, $n\ge1$, of columns of support at most two. Suppose
\begin{equation}\label{e:strict}
 |D|=3n-1,\qquad
 \partial(A)=3r(A)-|A|\ \ge1\qquad(\varnothing\ne A\subseteq D).
\end{equation}
There is a partition $D=J\sqcup Z$ with $|J|=2n$, $C_n(J)\ne0$, and $Z$ independent.
\end{thm}

\noindent
Indeed $r(D)=n$, since $3r(D)\ge |D|+1=3n$.
We call the columns chosen for the product in \eqref{e:topcoef} \emph{selected} and the $n-1$ columns of $Z$ \emph{unused}.
Their independence matters when a column moves from $Z$ into the product.
Section~\ref{s:finish} reduces the general case to this theorem by separating tight sets.

\subsection{Splitting while preserving strict sparsity}\label{s:strictsplit}
Assume \eqref{e:strict} with $n\ge2$.
The $3n-1$ columns have at most $6n-2$ nonzero entries in total.
Averaging over the $n$ rows gives a row $v$ with $d\le5$ nonzero entries.
Move it to the first position and negate columns as necessary, preserving independence and nonvanishing.
The columns meeting $v$ now have the form
\[
                (1,a_1),\ldots,(1,a_d)
\quad\text{in }\F_3\oplus\F_3^{n-1}.
\]
We call $1,\ldots,d$ the \emph{labels} at $v$ and $a_i$ the \emph{exterior part} of label $i$.
Each $a_i$ is zero or a signed unit vector $\pm e_j$.
Delete the $d$ incident columns and row $v$.
The remaining list $H$ in $\F_3^{n-1}$ consists of the \emph{old} columns.
The \emph{new} columns will be differences $a_i-a_j$.

If $H$ is nonempty, then $|H|\le3r(H)-1\le3(n-1)-1$ by \eqref{e:strict}, so $d\ge3$. If $H$ is empty, then $d=3n-1\ge5$, forcing $n=2$ and $d=5$.

\begin{lem}[An admissible split]\label{l:split3}
There are $d-3$ pairs of labels whose differences, when added to $H$, give a list satisfying \eqref{e:strict} in dimension $n-1$.
The pairs can be chosen disjoint except possibly in configuration \eqref{e:exception} below, where $d=5$ and the two chosen pairs share one label.
\end{lem}

\begin{proof}
Every difference has support at most two and $|H|+d-3=3(n-1)-1$. For $d=3$ we are done. For $d=4,5$ we must preserve strict sparsity.

\sub{Witnesses}
Say that $A\subseteq H$ \emph{spans} the pair $ij$, or is a \emph{witness} for it, if $a_i-a_j\in\langle A\rangle$.
For fixed $A$ this is equality modulo $\langle A\rangle$, hence an equivalence relation on labels.
If $A$ spans all pairs among $k\ge1$ labels, then after adjoining the first of the $k$ original columns, the other $k-1$ columns are in the enlarged span.
The rank rises by at most one.
Applying \eqref{e:strict} gives $3(r(A)+1)-|A|-k\ge1$, or
\begin{equation}\label{e:limit}
                     \partial(A)\ge k-2 .
\end{equation}
This holds even for $A=\varnothing$. In particular, no three exterior parts coincide.

Colour $ij$ \emph{red} if it has a witness of deficiency at most one, and \emph{blue} otherwise.
A zero difference is red with empty witness.
Suppose we add one or two differences to $H$.
A violating sublist consists of an old part $A\subseteq H$ and a nonempty list $N$ of at most two new columns.
If a column of $N$ lies outside $\langle A\rangle$, then
\[
          \partial(A\cup N)\ge\partial(A)+3-|N|\ge1,
\]
even when $A$ is empty.
Thus a violation occurs precisely when $A$ spans every column in $N$ and $\partial(A)\le |N|$.
One blue pair can always be added.
Two blue pairs can be added together unless a common witness of deficiency at most two spans both.

\sub{Merging witnesses}
For $A,A'\subseteq H$ write $U=\langle A\rangle$ and $W=\langle A'\rangle$. The dimension formula for $U+W$ gives
\begin{equation}\label{e:merge}
 \partial(A\cup A')=\partial(A)+\partial(A')
                -\bigl(3\dim(U\cap W)-|A\cap A'|\bigr).
\end{equation}
The term subtracted is
\[
  \partial(A\cap A')+3\bigl(\dim(U\cap W)-r(A\cap A')\bigr).
\]
Both summands are nonnegative since $\langle A\cap A'\rangle\subseteq U\cap W$.
If $U\cap W\ne0$, the first summand is at least one when $A\cap A'\ne\varnothing$, and otherwise the second is at least three.
If $A$ and $A'$ span a common blue pair, the term subtracted is at least two.
Indeed, equality to one would force $\partial(A\cap A')=1$ and $\langle A\cap A'\rangle=U\cap W$, giving a red witness for the pair.

We will use two consequences of \eqref{e:merge}.
Witnesses of deficiency at most one whose spans share a nonzero vector have union of deficiency at most one.
Witnesses of deficiency at most two spanning a common blue pair have union of deficiency at most two.

\sub{Red triangles}
Every red triangle has a single witness of deficiency at most one for all three pairs.
If one difference is zero, the other two agree up to sign, so either witness suffices.
Otherwise take three witnesses of deficiency one.
If two spans meet nontrivially, the union of their witnesses has deficiency at most one and spans the third difference by subtraction.
If the spans meet pairwise trivially, their lists are disjoint, since $H$ has no zero column.
The three nonzero differences sum to zero when oriented cyclically.
The rank of the union is therefore at most the sum of the three ranks minus one, giving deficiency at most $3-3=0$, a contradiction.

Four labels cannot form a red clique.
Some pair has nonzero difference by \eqref{e:limit} with $A=\varnothing$.
The two red triangles through this pair have witnesses whose union has deficiency at most one and spans all six pairs, contradicting \eqref{e:limit} for $k=4$.
Thus a blue pair exists when $d=4$, settling that case.

\sub{Disjoint blue pairs}
Let $d=5$ and suppose no two disjoint blue pairs can be added together.
We show first that there cannot even be two disjoint blue pairs.
Suppose to the contrary that $ij$ and $kl$ are disjoint and blue.
Choose an inclusion-maximal $M\subseteq H$ of deficiency at most two spanning both.
Such a witness exists by the test above.
Let $x$ be the fifth label.

If $ix$ or $jx$ is blue, it has a joint witness of deficiency at most two with $kl$.
The union of that witness and $M$ still has deficiency at most two since both span $kl$.
Maximality forces this union to equal $M$.
Thus $M$ spans both $ix$ and $jx$, since it also spans $ij$.
If both $ix$ and $jx$ are red, the union of their red witnesses has deficiency at most two by \eqref{e:merge} and spans $ij$.
Taking its union with $M$ along the common blue pair $ij$ gives the same conclusion.
Interchanging $ij$ and $kl$ shows that $M$ spans $kx,lx$ as well.
Now $M$ spans all pairs on five labels, contradicting \eqref{e:limit}.

The blue pairs therefore intersect pairwise.
They have no common label, since the other four would form a red clique.
Two intersecting pairs and a pair avoiding their common endpoint must form a triangle, and no other pair meets all three.
Relabel so this triangle is on $3,4,5$.
Then $a_1=a_2$.
Otherwise the witnesses for the red triangles $\{1,2,x\}$, $x=3,4,5$, all span the nonzero vector $a_1-a_2$.
Taking their unions successively gives a witness of deficiency at most one for all five labels, again contradicting \eqref{e:limit}.
Thus
\begin{equation}\label{e:exception}
(a_1,a_2,a_3,a_4,a_5)=(a,a,a+p_1,a+p_2,a+p_3).
\end{equation}
Each $p_i\in\F_3^{n-1}$ is nonzero since three exterior parts cannot coincide.
The pairs from label $1$ to labels $3,4,5$ are red, so each $p_i$ has a witness in $H$ of deficiency one.

\begin{center}
\begin{minipage}{\linewidth}\centering
\begin{tikzpicture}[scale=.95,every node/.style={font=\small}]
\coordinate (a) at (-1.2,1.15); \coordinate (b) at (-1.2,-1.15);
\coordinate (p) at (1.35,0); \coordinate (q) at (2.75,1.05);\coordinate (r) at (2.75,-1.05);
\draw[rust, densely dashed, line width=.9pt] (a)--(b);
\foreach \i in {a,b}{\foreach \j in {p,q,r}{\draw[rust,densely dashed,line width=.9pt] (\i)--(\j);}}
\draw[ink,line width=1.5pt] (q)--(p)--(r);
\draw[ink,line width=.7pt] (q)--(r);
\foreach \i in {a,b,p,q,r}{\fill[ink] (\i) circle (2.6pt);}
\node[left] at (a){$a_1=a$};\node[left] at (b){$a_2=a$};
\node[right=7pt,inner sep=1pt] at (p){$3$};
\node[right] at (q){$a_4=a+p_2$};\node[right] at (r){$a_5=a+p_3$};
\end{tikzpicture}

\captionof{figure}{The exceptional split in \eqref{e:exception}. Dashed edges represent red pairs. The two thick blue edges share label $3$, with exterior part $a_3=a+p_1$.}\label{fig:split}
\end{minipage}
\end{center}
Take the blue pairs $34,35$ in Figure~\ref{fig:split}, with differences $b=p_1-p_2$ and $c=p_1-p_3$.
The union of the witnesses for $p_1$ and $p_2$ has deficiency at most two and spans $b$.
If another witness of deficiency at most two spanned both $b$ and $c$, their union would still have deficiency at most two by the common blue pair $34$.
It would span $p_1,p_2,p_3$ and hence all pairs on the five labels, contradicting \eqref{e:limit}.
Thus $b,c$ can be added together.
\end{proof}

\noindent
In \eqref{e:exception} we will use that some $A\subseteq H$ satisfies
\begin{equation}\label{e:pwit}
               p_1\in\langle A\rangle,\qquad |A|=3r(A)-1 .
\end{equation}
This witness will force a repeated factor to have zero top coefficient in the recovery step.

\sub{Two lemmas for the recovery step}
The first lemma controls the possible coefficients when two labels are left unused. The second bounds the number of factors from a fixed subspace.

\begin{lem}[Five labels]\label{l:five}
Partition five labels into at least two classes. Call a pair \emph{cross-class} if its labels belong to different classes. Suppose $f_i\in\F_3$ satisfy
\begin{equation}\label{e:five}
           \sum_{k\ne i,j}f_k=0 \qquad\text{for each cross-class pair }ij .
\end{equation}
The values $f_i$ are constant, except possibly on the singleton in a partition of sizes $1,4$. In particular, the three values outside any cross-class pair are equal.
\end{lem}
\begin{proof}
For every cross-class pair $ij$ we have $f_i+f_j=\sum_k f_k$.
Holding $j$ fixed outside a class shows that $f$ is constant within that class.
With at least three classes, any two constants can be compared using a label in a third class.
With classes of sizes $2,3$ and respective constants $u,w$, equation~\eqref{e:five} gives $u+2w=0$, hence $u=w$.
For sizes $1,4$ the equation reduces to $3w=0$ and leaves the singleton unrestricted.
\end{proof}

\begin{lem}[Dimension bound]\label{l:dim}
If more than $2h$ columns of a list $J$ of size $2r$ in $\F_3^r$ lie in an $h$-dimensional subspace, then $C_r(J)=0$.
\end{lem}
\begin{proof}
Change coordinates so that the subspace is spanned by the first $h$ coordinate vectors.
The corresponding factors use only $z_1,\ldots,z_h$.
Every monomial in the product then has degree greater than $2h$ in those variables, whereas the top monomial has degree exactly $2h$ in them.
\end{proof}
\subsection{Recovering the coefficient}\label{s:recover}
\begin{proof}[Proof of Theorem~\ref{t:strong}]
We induct on $n$.
In rank one take both columns.
For $n>1$ use Lemma~\ref{l:split3} and put $s=n-1$.
The smaller list is $H$ with $d-3$ new columns.
By induction partition it into a product of $2s$ columns with nonzero top coefficient and an independent remainder of size $s-1$.

Let $U$ be the old columns in the product and $Z=H\setminus U$ the unused old columns.
Write $z_v$ for the variable of the deleted row and $z_1,\ldots,z_s$ for those of the other rows.
Write $t$ for the number of new columns in the product, so $|U|=2s-t$.
Define the symmetric $t$-linear form
\[
 T(y_1,\ldots,y_t)=
 [z_1^2\cdots z_s^2]\Bigl(\prod_{u\in U}l_u(z)\Bigr)
                                    \prod_{j=1}^t l_{y_j}(z).
\]
For $t=0$ this is a scalar. On the selected new columns it is nonzero. The unselected new columns together with $Z$ are independent. In particular,
\[
             |Z|=s-1-(d-3-t)=s+2+t-d.
\]
To restore row $v$ while keeping $U$ fixed we need $t+2$ incident columns, since $|U|+t+2=2n$.
We can also change the selection of old columns if the restored product has $2n$ factors, nonzero top coefficient and independent complement.
As $0\le t\le d-3\le2$, there are four cases to consider, namely $t=0$ and $(d,t)=(4,1),(5,1),(5,2)$.

\sub{Reading the coefficient at the deleted row}
If the selected old columns are $U$ and we select $t+2$ incident columns with labels in $I$, taking the coefficient of $z_v^2$ gives
\begin{equation}\label{e:starcoef}
                 \sum_{\substack{K\subseteq I\\|K|=t}} T(a_i:i\in K).
\end{equation}
Exactly two factors $z_v+l_{a_i}(z)$ supply $z_v$, and the remaining $t$ factors give the indicated term.
Suppose the unused incident labels form a nonempty set $I_0$, and fix $i_0\in I_0$.
Subtracting column $(1,a_{i_0})$ from each of the other unused incident columns shows that the unused columns together with $Z$ are independent exactly when
\[
         a_i-a_{i_0}\quad(i\in I_0\setminus\{i_0\})
         \quad\text{are independent modulo }\langle Z\rangle .
\]
The same test applies with $Z\setminus\{x\}$ if $x\in Z$ moves into the product.

\sub{Case 1. No new column selected, $t=0$}
For $t=0$ all $d-3$ split differences are independent modulo $\langle Z\rangle$.
Thus the affine span of the exterior points in this quotient has dimension at least $d-3$.
Leave $d-2$ affinely independent labels unused and take the other two.
Formula \eqref{e:starcoef} is the nonzero scalar $T$.
This includes $d=3$.

\sub{Case 2. Four labels, $t=1$}
For $d=4$ the only remaining case is $t=1$.
Select three incident columns.
The four possible coefficients are the sums of three of the four values $T(a_i)$.
Their differences include, up to sign, the nonzero value on the split difference.
Choose a nonzero sum.
Only one incident column is unused, so independence is automatic.

\sub{A bound for the exceptional split}
In the exceptional split \eqref{e:exception} use the witness $A$ in \eqref{e:pwit}, of rank $h$. Since $Z$ is independent,
\begin{equation}\label{e:count}
                |U\cap A|\ge 2h-1.
\end{equation}
Indeed, at most $h$ of the $3h-1$ columns of $A$ are in $Z$.
If $p_1\notin\langle Z\rangle$, at most $h-1$ are in $Z$, since $h$ of them would span $A$ and hence $p_1$.
This strengthens \eqref{e:count} to $|U\cap A|\ge2h$.
Applying Lemma~\ref{l:dim} in $\langle A\rangle$ gives
\begin{equation}\label{e:vanishing}
 \begin{aligned}
 T(p_1)&=0 &&\text{if }t=1\text{ and }p_1\notin\langle Z\rangle,\\
 T(p_1,p_1)&=0 &&\text{if }t=2 .
 \end{aligned}
\end{equation}

\sub{Case 3. Five labels, $t=1$}
Call the selected difference $b$ and the other $c$.
In the exceptional case interchange $p_2,p_3$ if necessary to make $b=p_1-p_2$, $c=p_1-p_3$.
We have $T(b)\ne0$ and $c\notin\langle Z\rangle$.
Partition the five labels by equality of $a_i$ modulo $\langle Z\rangle$.

If no choice works, leaving any cross-class pair unused gives zero coefficient, since its difference is independent modulo $\langle Z\rangle$.
By \eqref{e:starcoef} we have \eqref{e:five} for $f_i=T(a_i)$.
The pair defining $c$ is cross-class.
For disjoint split pairs, the two labels defining $b$ are outside that pair.
Lemma~\ref{l:five} makes their values equal, contradicting $T(b)\ne0$.

In the exceptional split the values on $3,4$ differ, while $3,5$ are in different classes.
By Lemma~\ref{l:five} the partition has sizes $1,4$.
Its singleton must belong to both pairs, so it is label $3$.
In particular, $a+p_1$ is in a different class from $a$ and has a different value of $T$.
This gives $p_1\notin\langle Z\rangle$ and $T(p_1)\ne0$, contradicting \eqref{e:vanishing}.

\sub{Case 4. Five labels, $t=2$}
Write $b,c$ for the two selected differences, using $b=p_1-p_2$ and $c=p_1-p_3$ in the exceptional split.
Then $T(b,c)\ne0$.
Now $Z$ is independent of size $s-1$, so $L=\langle Z\rangle$ is a hyperplane of $\F_3^s$.
Write $W=\langle a_i-a_j:1\le i,j\le5\rangle$.
Suppose the required partition cannot be recovered.
Leaving just label $i$ unused at $v$ always preserves independence.
Thus
\begin{equation}\label{e:Qs}
      Q_i:=\sum_{\substack{k<l\\ k,l\ne i}}T(a_k,a_l)=0
                       \qquad(1\le i\le5).
\end{equation}
There is a second family of equations.
Move any $x\in Z$ into the product, setting $L_x=\langle Z\setminus\{x\}\rangle$.
Leave labels $i,j$ unused.
If $a_i-a_j\notin L_x$, independence holds, and our assumption forces
\begin{equation}\label{e:swap}
              \sum_{k\ne i,j} T(x,a_k)=0 .
\end{equation}
This is the step for which the induction must remember the unselected columns.

\begin{claim}
For four distinct labels $i,j,k,l$ we have $T(a_i-a_j,a_k-a_l)=0$.
\end{claim}
\begin{proof}
Put $u=a_i-a_j$, $w=a_k-a_l$.
First suppose $u\in L$.
Expand $u$ in the basis $Z$ of $L$.
For every $x$ with nonzero coefficient we have $u\notin L_x$.
Apply Lemma~\ref{l:five} to \eqref{e:swap}, with classes modulo $L_x$ and values $T(x,a_m)$.
The three values outside $i,j$ are equal, so $T(x,w)=0$.
Summation gives the claim.
By symmetry this also handles $w\in L$.

Now suppose $u,w\notin L$.
The partition modulo $L$ has two disjoint cross-class pairs.
Every partition modulo $L_x$ refines it, hence still has these two pairs and cannot have type $1,4$.
By \eqref{e:swap} and Lemma~\ref{l:five}, the values $T(x,a_m)$ are constant in $m$ for each $x\in Z$.
Thus $T(L,W)=0$.

By symmetry the restriction of $T$ to $W\times W$ vanishes if either argument lies in $W\cap L$.
It therefore factors through $W/(W\cap L)$ in both arguments.
This quotient is one-dimensional since $L$ is a hyperplane and $u\in W\setminus L$.
Taking a linear functional $\pi$ with kernel $L$, we obtain
\[
T(y,y')=\kappa\,\pi(y)\pi(y')\qquad(y,y'\in W)
\]
for a scalar $\kappa$.

For every distinct $i,j$, cancel the three terms common to $Q_i$ and $Q_j$ to get
\[
      0=Q_i-Q_j=T\left(a_j-a_i,\ \sum_{m\ne i,j}a_m\right).
\]
The second argument lies in $W$ since it equals $\sum_{m\ne i,j}(a_m-a_i)$ in characteristic three.
If $\kappa\ne0$, then for each cross-class pair modulo $L$ we can divide by $\kappa(\pi(a_j)-\pi(a_i))$.
We get \eqref{e:five} for the five values $\pi(a_m)$ partitioned by equality.
Lemma~\ref{l:five} excludes two disjoint cross-class pairs in such a partition.
Hence $\kappa=0$, proving the claim.
\end{proof}
\noindent
For disjoint split pairs the claim contradicts $T(b,c)\ne0$.
In \eqref{e:exception}, use label $1$ for one copy of $a$ and label $2$ for the other.
Applying the claim to the corresponding disjoint pairs gives
\[
  T(p_1,p_2)=T(p_1,p_3)=T(p_2,p_3)=0.
\]
Also $T(p_1,p_1)=0$ by \eqref{e:vanishing}. Bilinearity now gives $T(p_1-p_2,p_1-p_3)=0$, again a contradiction.
\end{proof}

\subsection{Removing the strictness hypothesis}\label{s:finish}
\begin{proof}[Proof of Theorem~\ref{t:snw}]
For $r=0$ take $J=\varnothing$. Otherwise matroid union and \Pq3 give a union $D$ of three disjoint independent lists of total size $3r-1$, trimming if necessary. Then $|Y|\le3r(Y)$ for all $Y\subseteq D$, and $r(D)=r$ since $3r(D)\ge3r-1$.

We prove the existence of a $2r$-column set with nonzero coefficient for any sparse list of size $3r-1$ or $3r$, using induction on rank.
Rank zero is immediate.
In the size-$3r$ case first discard one column, which again preserves rank.
If no nonempty set has deficiency zero, use Theorem~\ref{t:strong} after retaining $r$ independent rows.

Otherwise take a tight set $A$ of rank $h$.
Then $3h=|A|\le3r-1$, so $0<h<r$.
Its restriction is sparse, and the quotient on the remaining columns is sparse of size $3(r-h)-1$.
Indeed apply sparsity to $A\cup Y$ and subtract $3h$.
Both lists still have representations with at most two nonzero entries per column.
For restriction retain independent rows.
For contraction eliminate one pivot column at a time.
A unit drops one coordinate, and $e_i\pm e_j$ identifies two coordinates up to sign.
No support grows.

Choose the two nonzero coefficients by induction.
In coordinates adapted to $\langle A\rangle$ the first $2h$ selected factors use only the first $h$ variables.
They exhaust the degree available in those variables in the top monomial.
The remaining selected factors must supply only quotient variables.
The desired coefficient is therefore the product of the two nonzero coefficients.

This proves existence of $J$ with $C_r(J)\ne0$.
Lemma~\ref{l:lists} gives completion, and Lemma~\ref{l:dim} gives $|Y|\le2r(Y)$ for every $Y\subseteq J$.
By Edmonds' partition theorem~\cite{E}, $J$ splits into two independent lists, each necessarily of size $r$.
By \eqref{rank} these lists are independent over $\R$, so they are frame bases.
\end{proof}

\subsection{Vertex and cycle polynomials}\label{poly}
The existence of a nonzero top coefficient has two equivalent polynomial formulations, one using the rows and one using the flow space.
Let $M$ be the matrix of the selected rows of $B$ and let $y_e$ be a variable for each edge.
Put $u_i=\sum_e M_{ie}y_e$.
The space $\ker M\subseteq\F_3^E$ consists of all ternary flows.
For an ideal $I$ we write $P\ne0\bmod I$ when $P\notin I$.
\begin{cor}\label{cycle}
Under \Pq3,
\[
 Q=\prod_{i=1}^{r}u_i^2\ne0\quad\bmod (y_e^2:e\in E).
\]
If $\ell_e$ is the $e$th edge value in any linear coordinates $x_1,\ldots,x_{|E|-r}$ on $\ker M$, then
\[
               \prod_{e\in E}\ell_e(x)\ne0\quad\bmod(x_j^3:1\le j\le |E|-r).
\]
\end{cor}
\begin{proof}
The coefficient of $\prod_{e\in J}y_e$ in $Q$ is $(2!)^r C_r(J)$, nonzero for the set produced above. Conversely, a surviving squarefree monomial has this form for some $J$.

In the larger ring $\F_3[y_e:e\in E]/(y_e^3:e\in E)$, multiplication by $\prod_e y_e$ kills exactly the monomials containing a square.
On the other hand the annihilator of $Q$ in this ring is $(u_1,\ldots,u_r)$, since we may complete the independent forms $u_i$ to a coordinate system.
In these coordinates $Q$ contains the square of each $u_i$, so exactly the monomials divisible by some $u_i$ annihilate it.
Hence nonvanishing of the squarefree part of $Q$ is equivalent to survival of $\prod_e y_e$ after quotienting by the $u_i$.
The latter quotient is the truncated polynomial algebra on $\ker M$, with $y_e$ mapping to $\ell_e$.
The cube ideal is invariant under linear changes of variables in characteristic three.
\end{proof}
\subsection{The complement in a tight list}
In Theorem~\ref{t:snw}, setting the values outside $J$ to zero gives a $\Z_3$-connected spanning subgraph of size $2r$ with the same boundary space.
Alternatively fix arbitrary two-element lists on \emph{all} edges.
Each target has at least $2^{|E|-2r}$ realizations, since the choices outside $J$ are independent.
The next proposition gives a sufficient condition for the unused edges of a tight packing to form a basis.
For ordinary graphs the condition can be enforced on each minimal tight piece.

\begin{prop}\label{tight}
Let $D$ be a union of three disjoint bases of rank $r>0$ with no proper nonempty tight subset.
Suppose $D$ is represented in $\F_3^r$ by columns of support at most two, one of which, $e$, has support one.
Then some $J\subseteq D$ of size $2r$ has $C_r(J)\ne0$ and $D\setminus J$ a basis.

In particular, in every ordinary graph that is the union of three disjoint spanning trees, the complement can be chosen to be a spanning tree, even in the presence of proper tight subsets.
\end{prop}
\begin{proof}
Take two copies of $D-e$ on disjoint coordinate sets and add the column $(e,-e)$.
The resulting list has $6r-1$ members and satisfies \eqref{e:strict}.
A sublist meeting both blocks has deficiency at least two before adding the new column.
When a block is empty the new column raises rank.
The new column has support two by the assumption on $e$.
Apply Theorem~\ref{t:strong}.

If the new column is used in the product, one block contributes $2r-1$ old factors and the other contributes $2r$.
In the former block the product completed by $e$ has nonzero coefficient, and all $r$ unused columns there are independent.
If the new column is unused, both blocks contribute $2r$ factors with nonzero coefficient.
The independent remainder implies that $e$ is outside the span of the unused columns in at least one block.
In that block restore $e$ to the complement.

For ordinary graphs, split off a proper nonempty tight set when one exists.
The restriction and contraction are again unions of three bases.
Nonzero coefficients multiply as above, and the two complementary bases combine into a basis.
In a minimal tight piece, all edges lie in one component, since otherwise each component with edges would itself be tight.
Omit isolated vertices and delete the row of one vertex, called the \emph{root}.
The remaining rows are independent, and every edge at the root now has just one nonzero entry.
The first assertion applies.
\end{proof}

\sect{Cuts, prescriptions and reduced graphs}\label{sec:cuts}
For $X\subseteq V$ let $\delta(X)$ be the set of links with exactly one end in $X$, and put $d(X)=|\delta(X)|$ and $\ep(X)=\ep(G[X])$.
A \emph{shore} is a nonempty proper vertex set, and a \emph{$k$-shore} is a shore $X$ with $d(X)=k$.
For example, a balanced five-shore induces a balanced graph and has five links leaving it.
We count cuts as edge sets, so complementary shores give the same cut.

The following signed counterpart of the Nash--Williams--Tutte partition criterion~\cite{NW61,T61} turns frame packing into a cut condition.
The term $\ep(X)$ accounts for the internal deletions needed to make $G[X]$ balanced.
Graphs in this section have no half-edges.

\begin{prop}[Exact cut test]\label{cuttest}
For a positive integer $q$ and any signed graph, \Pq q is equivalent to the following inequalities.
For every family of pairwise disjoint nonempty vertex sets $X_1,\ldots,X_t$, put $U=V\setminus\bigcup_i X_i$.
Then
\begin{equation}\label{exactcut}
       \sum_{i=1}^t\big(2q-d(X_i)-2\ep(X_i)\big)
               \le 2+2q b(E)+d(U).
\end{equation}
For $q$ disjoint frame bases, the same test holds with the initial $2$ on the right removed.
\end{prop}
\begin{proof}
Delete all links between distinct parts $X_1,\ldots,X_t,U$, and delete a minimum balancing set within each $X_i$. The number removed is
\[
         \frac12\left(\sum_i d(X_i)+d(U)\right)+\sum_i\ep(X_i).
\]
The remaining graph has at least $t$ balanced components.
Inserting this deletion in \Pq q gives \eqref{exactcut} by \eqref{rank}.
Conversely take the $X_i$ to be the balanced components of $(V,A)$.
At least the displayed number of edges lie outside $A$, and $r-r(A)=t-b(E)$.
This proves both versions.
\end{proof}

\sub{Partitions}
For a connected unbalanced graph, \Pq q follows if $\ep(G)\ge q-1$ and every partition into $p\ge2$ parts has at least $qp-1$ crossing edges.
Indeed, use the components of $(V,A)$ as parts.
In the one-part case, making the graph balanced costs at least $\ep(G)$ deletions.
In the balanced case the exact threshold is $q(p-1)-1$.
The thresholds differ by $q$ because a connected unbalanced graph has rank $|V|$, while a connected balanced graph has rank $|V|-1$.

\begin{cor}[Five-edge cuts]\label{fivecut}
Let $G$ be connected with $\lambda\ge5$ and let $h_b$ be the maximum number of pairwise disjoint shores $X$ with $d(X)=5$ and $G[X]$ balanced.
Each of the following implies \Pq3 and hence the full conclusion of Theorem~\ref{t:snw}.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\ep(G)\ge2$ and $h_b\le3$.
\item $G$ is balanced and $h_b\le9$.
\end{enumerate}
In particular one may replace the bounds on $h_b$ by the same bounds on the total number of five-edge cuts.
\end{cor}
\begin{proof}
In \eqref{exactcut} with $q=3$, the only proper sets making positive contributions are balanced five-shores, each contributing one.
If $U=\varnothing$ and all parts are proper, the left side is even because each crossing edge is counted twice.
Thus the bounds $3$ and $9$ reduce to $2$ and $8$, respectively, exactly the two possible right sides.
If $\varnothing\ne U\ne V$, then $d(U)\ge5$ suffices.
For the family consisting only of $V$, the inequality is $\ep(G)\ge2$ in the unbalanced case and is automatic in the balanced case.

Two disjoint shores with the same cut exhaust $V$ by connectedness.
In that event the family has only two members.
In every larger disjoint family the cuts are distinct, proving the last assertion.
\end{proof}

Counting only disjoint balanced shores allows nested cuts and cuts around unbalanced subgraphs.

\begin{cor}[Prescribed edges]\label{pin}
Suppose $\lambda(G)\ge6$, $\ep(G)\ge2$ and $D$ is a set of at most $\lambda(G)-5$ edges.
Every prescription of signs on $D$ extends to every ternary boundary if and only if $\ep(G-D)\ge2$.
In that case a fixed set of $2|V|$ edges outside $D$ suffices for all completions as in Theorem~\ref{t:snw}.
\end{cor}
\begin{proof}
Every partition into $p\ge2$ parts retains at least $\lambda p/2-(\lambda-5)\ge3p-1$ crossing edges.
Apply the partition criterion and subtract the prescribed contribution.
Conversely, switch $G-D$ to have at most one negative edge if possible.
Its boundary total then takes at most two values.
A fixed translation cannot cover all three.
\end{proof}

\sub{Contraction}
For $\varnothing\ne\Lambda\subseteq\Z_q$, a list is \emph{$\Lambda$-universal} if every vector in its $\Z_q$-span is a linear combination of its columns with every coefficient in $\Lambda$.
The choices $\Lambda=\{1,-1\}$ and $\Lambda=\Z_q\setminus\{0\}$ give strong $\Z_q$-connectivity and $\Z_q$-connectivity, respectively.

\begin{lem}[Contraction principle]\label{l:contract}
Suppose the sublist indexed by $S\subseteq E$ is $\Lambda$-universal.
Let $G/S$ be the list of images of the remaining columns in $\Z_q^V/\langle S\rangle$, where the span is taken over $\Z_q$.
If $G/S$ is $\Lambda$-universal, so is the original list.
\end{lem}
\begin{proof}
Given a target in the span of $E$, realize its image in the quotient using the columns outside $S$.
The difference between the target and their contribution belongs to $\langle S\rangle$, so it can be realized using $S$.
\end{proof}
For a connected balanced subgraph, switch it positive and identify its vertices.
For a connected unbalanced subgraph on $X$ and $q$ odd, the span is $\Z_q^X$.
Contraction deletes the rows of $X$ and turns links leaving $X$ into half-edges at their other ends.
This is the linear form of the contraction principle in~\cite{LLMZ}.

\sub{Density and reduced graphs}
Call a graph \emph{reduced} if it has no $\Z_3$-connected subgraph with an edge. We first record a density consequence of Theorem~\ref{t:snw} for signed graphs.

\begin{prop}\label{density}
If $r>0$ and $|E|\ge3r-1$, some connected subgraph with an edge is $\Z_3$-connected.
Consequently a graph with no such subgraph satisfies $|E(H)|\le3r(H)-2$ on every nonempty edge subgraph $H$.
\end{prop}
\begin{proof}
Discard positive loops, which themselves give the conclusion if present.
Maximize $|F|-3r(F)$ over nonempty sets.
The maximum is at least $-1$.
Comparing with each nonempty $A\subseteq F$ and then with the empty set proves \Pq3 on $F$.
Apply Theorem~\ref{t:snw} and take any component with an edge.
\end{proof}
For a connected reduced graph with an edge, Proposition~\ref{density} gives $|E|\le3|V|-2$ in the unbalanced case and $|E|\le3|V|-5$ in the balanced case.
A connected graph of frustration one cannot be $\Z_3$-connected, since after switching the unique negative edge prevents total zero.

For ordinary graphs, a reduced graph on $p$ vertices is simple and has at most $3p-6$ edges for $p\ge3$~\cite[Theorem~14]{J}, and at most $3p-7$ for $p\ge5$~\cite[Theorem~25]{J}.
Indeed, in a connected ordinary graph satisfying \Pq3, contract $\Z_3$-connected subgraphs successively, discarding loops. If $p\ge2$ vertices remain, the partition into contracted parts has at least $3p-4$ crossing edges. This contradicts simplicity for $p=2$ and the first bound for $p\ge3$. Lemma~\ref{l:contract} lifts every zero-sum target from the final vertex.

The stronger bound on ordinary reduced graphs gives the following signed result.

\begin{thm}[Small frustration]\label{smallf}
Let $\lambda\ge5$, $f=\ep(G)\in\{0,2,3,4\}$ and let $h$ count a largest family of pairwise disjoint five-shores, without a balance requirement. If
\[
                             h\le 13-2f ,
\]
then $G$ is $\Z_3$-connected.
\end{thm}
\begin{proof}
Switch to $f$ negative edges.
Each cut contains at least as many positive as negative links, since otherwise switching one shore reduces $f$.
Thus the positive graph is $3$-edge-connected.
Contract its connected $\Z_3$-connected subgraphs on at least two vertices successively, discarding loops, until one vertex or a reduced graph on $p\ge2$ vertices remains.
By Lemma~\ref{l:contract} each contracted part is internally $\Z_3$-connected.
The reduced graph is simple since two parallel edges already suffice to realize every zero-sum boundary on two vertices.

If $p\ge2$, summing the cut sizes of the parts gives at least $6p-h$ before division by two. Hence there are at least $3p-\lfloor h/2\rfloor$ crossing edges, of which at least
\[
        3p-\lfloor h/2\rfloor-f\ge3p-6
\]
are positive.
For $p\ge5$ this contradicts the bound $3p-7$ in~\cite[Theorem~25]{J}.
Minimum degree three excludes $p=2,3$.
For $p=4$ only $K_4$ is possible.
Each of the four parts has at least five outgoing links, so at least ten links cross.
At least $10-f$ are positive, while $K_4$ has only six edges.
Thus $f=4$.

When the contraction ends at one vertex, choose signs on the negatives to attain the required total and solve the remaining zero-sum target in the positive graph.
This is possible for $f=0$ by compatibility and for $f\ge2$ since two signs multiplied by two realize all residues.

In the $K_4$ case each part has three positive links leaving it, so at least two negative links leave each part.
In particular all four negative edges cross between parts.
Choose two negative links with different unordered pairs of endpoint parts.
Give them opposite signs, using reference columns with positive entries, and use the other two negatives to realize the prescribed total.
Swapping the opposite signs changes the residual boundary of the four parts and preserves its sum.
One choice therefore leaves a nonzero zero-sum boundary.
Every such boundary is realized on $K_4$.
Up to permutation and reversal the possibilities are $(1,-1,0,0),(1,1,-1,-1),(1,1,1,0)$, realized by the tournament outdegree sequences $(2,1,3,0),(2,2,1,1),(2,2,2,0)$, respectively.
Lift through the contracted parts.
\end{proof}
Theorem~\ref{smallf} gives a boundary realization with up to thirteen pairwise disjoint five-shores in an ordinary graph, whereas Corollary~\ref{fivecut} gives a fixed two-basis certificate for nine.

\sect{Rounding and congruent lifts}\label{sec:lift}
Let $k\ge2$ and $\varphi\in\Z_k^E$.
A \emph{congruent lift} of $\varphi$ is an integer vector $x$ with $x\equiv\varphi\pmod k$.
We look for one with a prescribed boundary, usually zero, and with entries in prescribed intervals.
If the representatives of $\varphi_e$ allowed on $e$ are $\alpha_e,\alpha_e+k,\ldots,\omega_e$, we write $x=\alpha+ky$ and seek
\[
   By=h,\qquad y\in\Z^E,\quad 0\le y_e\le L_e,\qquad L_e=(\omega_e-\alpha_e)/k .
\]
For an ordinary graph total unimodularity of $B$ rounds any real solution in this box to an integral one.
On a signed graph parity can obstruct rounding.
We derive a certificate of failure from Lov\'asz's factor theorem.
In terms of $x$ it becomes a statement about cuts, in which each edge contributes the largest magnitude that its interval allows in one direction.

\sub{Slack and parity}
We allow half-edges in the auxiliary lemmas.
All assertions about integer flows concern graphs without half-edges.
Let $L_e\ge0$ be integers and $h\in\Z^V$. We delete the edges with $L_e=0$, which play no role here.
For a potential $\eta\in\{-1,0,1\}^V$, a \emph{zero component} is a component of the graph induced by $\{v:\eta_v=0\}$, retaining half-edges at these vertices.

With $d_e=b_e^\tr\eta$ and $t_+=\max\{t,0\}$, define the \emph{slack}
\begin{equation}\label{slack}
\begin{aligned}
 D(\eta)&= \sum_eL_e(d_e)_+-\eta^\tr h\\
        &=\sum_{d_e>0}d_e(L_e-X_e)+\sum_{d_e<0}|d_e|X_e
        \qquad\text{if }X\in\R^E,\ BX=h .
\end{aligned}
\end{equation}
The first expression is the maximum of $\eta^\tr(By-h)$ over the real box $0\le y_e\le L_e$.
Thus $D(\eta)\ge0$ is necessary for a solution in the box.
The second measures the contribution of each edge. It holds for every real solution $X$, inside the box or not.

For a zero component $R$ without half-edges let $\one_R$ denote its indicator vector and set
\begin{equation}\label{par}
 P_R=h(R)-\sum_{e\in\delta(R),\,d_e>0}L_e\one_R^\tr b_e\pmod2,
 \qquad h(R)=\sum_{v\in R}h_v .
\end{equation}
Call $R$ \emph{odd} if $P_R=1$.
Indeed, each crossing link has $d_e=\pm1$.
To maximize $\eta^\tr By$, we would set its value to $L_e$ if $d_e>0$ and to zero otherwise.
An odd component then has odd residual demand in total.
Internal links and loops contribute even totals for integral values, so they cannot meet that demand.
Components containing a half-edge are excluded from this parity test.

\begin{lem}[Rounding obstruction]\label{l:round}
If the graph has no half-edges, suppose that $\sum_vh_v$ is even.
If $By=h$ has no integral solution with $0\le y_e\le L_e$, there is a potential $\eta\in\{-1,0,1\}^V$ whose odd zero components $R_1,\ldots,R_\ell$ are all unbalanced and satisfy
\begin{equation}\label{obstr}
 D(\eta)\le
 \begin{cases}\ell-2&\text{if the graph has no half-edges},\\
 \ell-1&\text{otherwise}.\end{cases}
\end{equation}
If $BX=h$ and $0\le\gamma\le X_e\le L_e-\gamma$ for all $e$, then $D(\eta)\ge\gamma\sum_{i=1}^{\ell}|\delta(R_i)|$.
\end{lem}
No real solution is assumed in the first assertion.
On the other hand, for a balanced graph a real solution in the box can always be rounded. Indeed, we would have $\ell=0$, and \eqref{obstr} would contradict $D(\eta)\ge0$.
\begin{proof}
We encode the integral system as a degree-constrained subgraph problem.
A pair of disjoint vertex sets witnessing the failure of the factor inequality will give the potential $\eta$.

\sub{Step 1. The auxiliary graph}
To replace $b_e$ by $-b_e$, replace $X_e$ by $L_e-X_e$ and $h$ by $h-L_eb_e$, where $b_e$ denotes the old column.
This change also sends $y_e$ to $L_e-y_e$, preserves \eqref{slack} and the parity of $\sum_vh_v$, and leaves \eqref{par} unchanged.
For a crossing edge the two maximizing values are complementary, and an internal edge changes the total demand by an even integer.
Use the column signs displayed in the introduction and $e_v$ for a half-edge.
Ignore zero columns.

Make $L_e$ unit copies of each edge $e$. Construct an ordinary graph $\Gamma$ as follows, using private auxiliary vertices for each copy.
\begin{itemize}
\item For a positive link with column $e_u-e_v$, use a path $u,z,v$ and prescribe degree one at $z$. Selecting $uz$ encodes one and selecting $zv$ encodes zero.
\item Retain a negative link. Its selection encodes one.
\item For a negative loop at $v$, use a triangle through $v$ with the two new vertices of demand one.
Either both edges at $v$ are selected, encoding one, or only the opposite edge is selected, encoding zero.
\item For a half-edge at $v$, join $v$ to a private \emph{free leaf} of allowed degree zero or one. Selecting this link encodes one.
\end{itemize}
At an original vertex $v$ prescribe degree $f(v)=h_v+\sum L_e$, where the sum is over the positive links $e$ entering $v$.
Each copy of such a link adds the complement of its encoded value at $v$, explaining this correction.
Summing the unit values gives precisely the desired integer variable in $\{0,\ldots,L_e\}$.
Conversely, any such value can be distributed among the copies.

A \emph{$(g,f)$-factor} is a spanning subgraph with degrees between $g$ and $f$ at every vertex.
Here $g=f$ is the prescribed demand except at free leaves, where $g=0$ and $f=1$.
By construction no such factor exists.
Lov\'asz's $(g,f)$-factor theorem~\cite{Lov} gives disjoint sets $S,T$ with
\begin{equation}\label{tutte}
f(S)+\deg_\Gamma(T)-g(T)-e_\Gamma(S,T)<o(S,T).
\end{equation}
Here $f(S),g(T)$ and $\deg_\Gamma(T)$ are sums over vertices, and $e_\Gamma(S,T)$ counts edges between the indicated sets.
The right side counts the components $K$ of $\Gamma-S-T$ containing no free leaf and having $f(K)+e_\Gamma(K,T)$ odd.
If an individual prescribed demand lies outside its degree range, \eqref{tutte} holds directly with $S$ a singleton for a negative demand or $T$ a singleton for an excessive one, the other set being empty.

Call such a pair a \emph{barrier} and write $\Delta$ for its \emph{deficit}, the right side minus the left side of \eqref{tutte}.
Then $\Delta\ge1$.
Without free leaves, reducing both sides modulo two gives $\Delta\equiv f(V(\Gamma))\pmod2$.
This sum is even.
Indeed $\sum_v h_v$ is even by assumption, and each positive link or negative loop adds two to the demand per copy.
Thus $\Delta\ge2$ in this case.

\sub{Step 2. Normalizing the barrier}
Move every auxiliary vertex out of $S\cup T$ without decreasing $\Delta$.
First consider a vertex of degree two and demand one.
Let $j$ count its edges to the opposite set, meaning $T$ for a vertex in $S$ and $S$ for one in $T$.
In either case the left side of \eqref{tutte} changes by $j-1$.
The changes in the odd count have the following lower bounds.
\begin{center}
\small
\begin{tabularx}{.96\linewidth}{@{}cccY@{}}
\toprule
$j$ & Change on left & Change in $o(S,T)$ & Effect in the remainder\\
\midrule
$0$ & $-1$ & $\ge-1$ & If two counted components merge, the enlarged component is still odd.\\
\addlinespace
$1$ & $0$  & $\ge0$ & An attached component keeps its parity.\\
\addlinespace
$2$ & $1$  & $+1$ & The new singleton is odd.\\
\bottomrule
\end{tabularx}
\end{center}
For a vertex moving from $S$, the parity contribution to the joined components is $1+j$.
For one moving from $T$, if $a$ of its neighbours are in the remainder then $a$ edges to $T$ disappear and $2-j-a$ appear.
The contribution is $1-a+(2-j-a)$, again $1+j$ modulo two.
This proves the table, including the case of two neighbours in a single component.
A component containing a free leaf was never counted.

For a free leaf with neighbour in the remainder, the left side drops by one and the odd count drops by at most one.
Otherwise the leaf becomes an uncounted singleton and the left side does not increase.
After all moves $S,T$ contain only original vertices.

Set $\eta=\one_T-\one_S$.
For every copy of a positive link with both ends in $S$ or both in $T$, its subdivision vertex is an isolated counted component.
Subtract one from both sides of \eqref{tutte} for each such component.
The new left side is $D(\eta)$.
In fact the demand term contributes $-\eta^\tr h$.
A positive link $u\to v$ contributes $\one_T(u)+\one_S(v)$ per copy before subtraction and $(\eta_u-\eta_v)_+$ afterwards.
A negative link contributes $(\eta_u+\eta_v)_+$, a negative loop $2(\eta_v)_+$ and a half-edge $(\eta_v)_+$.

On the right, a detached pair of loop auxiliaries has even total demand.
Every remaining counted component contains original vertices, which form one zero component $R$ of $\eta$ without half-edges.
Each internal positive link adds two to the total demand per copy, and the two auxiliaries of an internal loop also add two.
For a positive crossing link, the subdivision demand, the incoming correction at $R$ and the edge count to $T$ have combined parity $\one_{\{d_e>0\}}$ per copy.
For example, if the head is in $R$, the first two contributions cancel modulo two, leaving the indicator that the tail lies in $T$.
If the tail is in $R$, the contribution is one plus the indicator that the head lies in $T$.
Negative crossing links give this parity directly.
Since $\one_R^\tr b_e=\pm1$ on a crossing link, the remaining odd count is exactly the count in \eqref{par}.
Thus the number of odd zero components exceeds $D(\eta)$ by at least one, or at least two without half-edges.

\sub{Step 3. Removing balanced odd components}
Suppose an odd zero component $R$ is balanced.
Take switching signs $s_v=\pm1$ on $R$ annihilating its internal columns and zero elsewhere.
Passing to $\eta+s$ or $\eta-s$ changes $D$ by opposite amounts,
\[
 \pm s^\tr\left(\sum_{e\in\delta(R),\,d_e>0} L_eb_e-h\right).
\]
Indeed, each crossing coefficient starts at $\pm1$ and can reach zero but cannot change strictly across it.
The integer multiplying $\pm1$ is odd by \eqref{par} since $s_v\equiv1\pmod2$ on $R$.
Choose the change decreasing $D$ by at least one.
Exactly one counted component disappears, because different zero components are anticomplete.
Repeating this step proves \eqref{obstr}.
For the lower bound, the outgoing cuts of the remaining components are disjoint and $|d_e|=1$ on each.
In \eqref{slack} every such edge contributes at least $\gamma$ and all other contributions are nonnegative.
\end{proof}

\subsection{An exact criterion}\label{s:exact}
We return to $x=\alpha+ky$. Graphs have no half-edges from here to Section~\ref{frac}.
Fix integral representatives $\alpha_e\le\omega_e$ of $\varphi_e$ for each edge. An edge with $\alpha_e=\omega_e$ has a prescribed value.
For $\eta\in\{-1,0,1\}^V$ let $x^\eta_e=\omega_e$ if $d_e>0$ and $x^\eta_e=\alpha_e$ otherwise.
Thus $d_ex^\eta_e$ is the maximum of $d_et$ over $\alpha_e\le t\le\omega_e$.
Zero components are formed using only the edges with $\alpha_e<\omega_e$.

\begin{thm}[Exact criterion]\label{t:exact}
Let $\beta\in\Z^V$ satisfy $B\varphi\equiv\beta\pmod k$.
Let $\ell(\eta)$ count the zero components $R$ of $\eta$ for which the integer
\begin{equation}\label{oddcomp}
          \frac1k\sum_{v\in R}(Bx^\eta-\beta)_v
\end{equation}
is odd. There is a congruent lift $x$ of $\varphi$ with $Bx=\beta$ and $\alpha\le x\le\omega$ if and only if
\begin{equation}\label{crit}
     \sum_e d_ex^\eta_e-\eta^\tr\beta\ \ge\ k\,\ell(\eta)
     \qquad\text{for every }\eta\in\{-1,0,1\}^V .
\end{equation}
Suppose further that $\frac1k\sum_v(B\alpha-\beta)_v$ is even. If there is no such lift, some $\eta$ violates \eqref{crit} by at least $2k$ and has all its counted components unbalanced.
\end{thm}
\begin{proof}
Put $h=(\beta-B\alpha)/k$ and $L_e=(\omega_e-\alpha_e)/k$.
Since $d_ex_e^\eta=d_e\alpha_e+kL_e(d_e)_+$, the left side of \eqref{crit} is $kD(\eta)$.
A crossing edge of $R$ with $L_e>0$ has its other end outside the zero set. Hence \eqref{oddcomp} equals
\[
          -h(R)+\sum_{e\in\delta(R),\,d_e>0}L_e\one_R^\tr b_e ,
\]
and is odd exactly when $P_R=1$. The last assertion is Lemma~\ref{l:round}.

If $\sum_vh_v$ is odd there is no lift, since every column of $B$ has even sum.
For $\eta=0$ the integers \eqref{oddcomp} have odd sum, so one of them is odd and \eqref{crit} fails.
This proves sufficiency of \eqref{crit} in all cases.

Conversely let $x$ be a lift. The left side of \eqref{crit} is $\sum_ed_e(x_e^\eta-x_e)$, in which every term is a nonnegative multiple of $k$.
If $x=x^\eta$ on all edges leaving $R$ then \eqref{oddcomp} is the total of $B(x^\eta-x)/k$ on $R$, to which only edges inside $R$ contribute, each an even integer.
Thus each odd component has a crossing edge with $x_e\ne x_e^\eta$. Here $\alpha_e<\omega_e$, so this edge meets just one zero component, and it contributes at least $k$.
\end{proof}
The auxiliary graph in the proof of Lemma~\ref{l:round} has size linear in $|E|+\sum_eL_e$.
A lift can therefore be found by a factor algorithm, in polynomial time for bounded $L_e$.
For $k=6$, zero boundary and $|x_e|\le5$, a criterion of this kind is~\cite[Theorem~3.1]{HLLL6}.

\subsection{The cost of a cut}\label{s:cost}
Throughout this subsection let $\beta\in\Z^V$ satisfy $B\varphi\equiv\beta\pmod k$ and let $\hat\varphi$ be a vector of integral representatives of $\varphi$.
A congruent lift with boundary $\beta$ can exist only if
\begin{equation}\label{parity}
        \frac1k\sum_{v\in V}(B\hat\varphi-\beta)_v\ \text{ is even}.
\end{equation}
Indeed, the choice of representatives does not matter, since changing one of them by $k$ changes the sum by $0$ or $\pm2$, and a lift gives zero.
We call \eqref{parity} the \emph{parity condition}.
For odd $k$ it says that $\sum_v\beta_v$ is even, so it holds automatically for $\beta=0$.
It also holds for $\beta=0$ if $G$ is balanced, as one sees after switching to a positive graph.
For $k=6$ and $\beta=0$ the signed sum of the negative edge values, using the reference column signs, is three times the integer in \eqref{parity}.
The parity condition then says that an even number of negative edges have odd residue. We call such a modular $6$-flow \emph{balanced}.

Now prescribe the value $a_e$, a representative of $\varphi_e$, on a set $F$ of edges.
On every other edge suppose $\alpha_e<\omega_e$ and $\alpha_e\le0\le\omega_e$. Set
\[
 \mu_e=\min\{-\alpha_e,\omega_e\}\quad(e\notin F),\qquad
 \mu_e=|a_e|\quad(e\in F).
\]
Thus $\mu_e$ is the least magnitude that $e$ offers in one of its two directions.
When the interval consists of the two representatives of magnitude less than $k$ of a nonzero residue, $\mu_e$ is the smaller of their magnitudes. We call it the \emph{weight} of the residue, and the weight of a cut is the sum over its edges.
\begin{thm}[Cost of a failed lift]\label{t:cost}
Assume $B\varphi\equiv\beta\pmod k$ and the parity condition~\eqref{parity}. If there is no congruent lift with boundary $\beta$, values $a_e$ on $F$ and $\alpha_e\le x_e\le\omega_e$ elsewhere, there are pairwise disjoint connected unbalanced proper vertex sets $R_1,\ldots,R_\ell$, no two of them joined by an edge outside $F$, and integers $W_1,\ldots,W_\ell$ with
\begin{equation}\label{cost}
     W_i\equiv k\pmod2,\qquad
     W_i\ \ge\sum_{e\in\delta(R_i)}\mu_e+\sum_{v\in R_i}|\beta_v| ,
\end{equation}
such that
\begin{equation}\label{eq:def}
 \sum_{i=1}^{\ell}(k-W_i)\ \ge\ 2k-\sum_{v\in V}|\beta_v|-2\sum_{e\in F}|a_e| .
\end{equation}
If $F=\varnothing$ and $\beta=0$, then $\ell\ge2$, the $R_i$ are pairwise anticomplete, and $W_i=\sum_{e\in\delta(R_i)}|x'_e|$ for some $x'_e\in\{\alpha_e,\omega_e\}$.
\end{thm}
\begin{proof}
Put $\alpha_e=\omega_e=a_e$ on $F$ and take $\eta$ from the last part of Theorem~\ref{t:exact}. Let $R_1,\ldots,R_\ell$ be its odd components.
None is all of $V$, since in that case $\eta=0$ and \eqref{oddcomp} is even by the parity condition.
Let $q_v$ be the sum of $|\beta_v|$ and of $|a_e|$ over the ends at $v$ of edges in $F$, counting a loop twice. Define
\[
 W_i=\sum_{e\in\delta(R_i)\setminus F}d_ex_e^\eta+\sum_{v\in R_i}q_v .
\]
On an edge of $\delta(R_i)\setminus F$ we have $d_e=\pm1$, so $d_ex_e^\eta$ is $\omega_e$ or $-\alpha_e$, that is, $|x_e^\eta|$.
This gives the inequality in \eqref{cost}.
Edges outside $F$ inside $R_i$ contribute even totals to $R_i$. Modulo two, $W_i$ is therefore the sum of $Bx^\eta-\beta$ over $R_i$, an odd multiple of $k$.

Every term $d_ex_e^\eta$ with $e\notin F$ is nonnegative, and an edge outside $F$ belongs to at most one of the cuts. Also
\[
   \sum_{e\in F}d_ea_e-\eta^\tr\beta\ \ge-\sum_{\eta_v\ne0}q_v .
\]
Adding, and using that \eqref{crit} fails by at least $2k$, we get
\[
 \sum_iW_i\le\sum_ed_ex_e^\eta-\eta^\tr\beta+\sum_vq_v
      \le k(\ell-2)+\sum_v|\beta_v|+2\sum_{e\in F}|a_e| .
\]
This is \eqref{eq:def}. If $F=\varnothing$ and $\beta=0$, the left side of \eqref{crit} is nonnegative, so $\ell\ge2$. The last assertion holds with $x'=x^\eta$.
\end{proof}
Terms with $W_i\ge k$ can be omitted from \eqref{eq:def}.
The congruence in \eqref{cost} holds for the magnitudes actually used across the cut and may fail for the least ones.
It gains one unit at each cut, which is the difference between $k$ and $k-1$ in the following corollary.
For $k=6$ this distinction is made in~\cite[Section~3]{HLLL6}.

\begin{cor}\label{c:cut}
Suppose $B\varphi\equiv\beta\pmod k$ and \eqref{parity} holds. The lift in Theorem~\ref{t:cost} exists if
\[
 \sum_{v\in V}|\beta_v|+2\sum_{e\in F}|a_e|<2k
 \qquad\text{and}\qquad
 \sum_{e\in\delta(R)}\mu_e+\sum_{v\in R}|\beta_v|\ge k-1
\]
for every connected unbalanced proper vertex set $R$. If $F=\varnothing$ and $\beta=0$, it suffices that $\sum_{e\in\delta(R)}\mu_e\ge k-1$ for every doubly unbalanced cut $\delta(R)$.
\end{cor}
\begin{proof}
Since $W_i\ge k-1$ and $W_i\equiv k$ modulo two, we have $W_i\ge k$, contradicting \eqref{eq:def}.
If $F=\varnothing$ and $\beta=0$, the complement of each $R_i$ contains another member of the family.
\end{proof}

\begin{cor}[Prescribed values and boundaries]\label{c:prescribe}
Let $\varphi$ be nowhere-zero, let $\beta\in\Z^V$ with $B\varphi\equiv\beta\pmod k$ satisfy the parity condition, and suppose $\lambda(G)\ge k-1$.
Let $a_e$ represent $\varphi_e$ for each $e$ in a set $F$, and suppose
\[
        \sum_{v\in V}|\beta_v|+2\sum_{e\in F}|a_e|<2k .
\]
Then $\varphi$ has a congruent lift $x$ with $Bx=\beta$, $x_e=a_e$ on $F$ and $|x_e|<k$ off $F$.
The number $2k$ cannot be replaced by $2k+1$, even if $F=\varnothing$ or $\beta=0$.
\end{cor}
\begin{proof}
Every edge has weight at least one, so every cut has weight at least $k-1$. Apply Corollary~\ref{c:cut}.

For the last assertion with $\beta=0$, take $k$ parallel positive links, all directed from $u$ to $v$ and with residue one, and prescribe the value one on each.
For $F=\varnothing$, put $a=\lfloor k/2\rfloor$ and take vertices $u,v,s,t$ and links of residue one, with $a$ from $u$ to $s$, $k-a$ from $u$ to $t$, $k-a$ from $s$ to $v$ and $a$ from $t$ to $v$.
Add negative loops with column twice a unit vector at $s$ and $t$, with residues $a$ and $k-a$, and let $\beta=k(e_u-e_v)$.
These representatives have boundary $\beta+k(e_s+e_t)$, and every cut has at least $k-1$ links.
In a lift with $|x_e|<k$, the equations at $u$ and $v$ force the value one on every link.
The loop at $s$ then has value $a-k/2$, which is not congruent to $a$.
\end{proof}

\subsection{The effect of edge-connectivity}
\begin{proof}[Proof of Theorem~\ref{t:lift}, existence]
Put $t_e=\lceil(k-1)/\lambda_e\rceil$, taking $t_e=0$ for $\lambda_e=\infty$.
Let $\alpha_e,\omega_e$ be the least and greatest representatives of $\varphi_e$ of magnitude at most $k-1+t_e$. These are also the extremes for $M_k(\lambda_e)$, since the bounds differ only when $t_e=1$ and $\pm k$ cannot represent a nonzero residue.
The $k$ consecutive integers $t_e,\ldots,k-1+t_e$ contain a representative, and so do their negatives. Thus $\mu_e\ge t_e$.
A doubly unbalanced cut of size $j$ consists of edges with $\lambda_e\le j$. It satisfies
\[
      \sum_{e\in\delta(R)}\mu_e\ \ge\ j\left\lceil\frac{k-1}{j}\right\rceil\ \ge\ k-1 .
\]
Corollary~\ref{c:cut} with $F=\varnothing$ and $\beta=0$ gives the lift.
\end{proof}

\begin{prop}[Sharpness]\label{sharp}
For all integers $k\ge3$ and $\lambda\ge1$, some signed graph of edge-connectivity at least $\lambda$ has a nowhere-zero modular $k$-flow satisfying \eqref{parity} for $\beta=0$ such that every congruent integer flow has maximum magnitude at least $M_k(\lambda)$. For $\lambda\le k-2$ we can require $\lambda(G)=\lambda$.
\end{prop}
\begin{proof}
If $\lambda\ge k-1$, take a multiple of $k$, at least $\lambda$, of parallel positive links directed from one vertex to another, all of residue one. In every lift some value is negative and hence at most $1-k$.

Let $\lambda\le k-2$ and put $t=\lceil(k-1)/\lambda\rceil$. Then $t\ge2$ and $\lambda(t-1)\le k-2$.
Let $s$ be the member of $\{\lambda(t-1),\lambda(t-1)+1\}$ with $s\equiv k\pmod2$. Thus $s\le k-2$.
Take a star with $k$ leaves and replace each spoke by $\lambda$ parallel positive links directed out of the centre.
At each leaf give the links residue $t-1$, except that one of them has residue $t$ if $s=\lambda(t-1)+1$.
Add a negative loop with column $2e_v$ and residue $g=(s+k)/2$ at every leaf $v$. We have $1\le g\le k-1$.
The boundary of these representatives is $ks$ at the centre and $-s+2g=k$ at each leaf.
Their total divided by $k$ is $s+k$, which is even. Every cut contains one of the bundles, so $\lambda(G)=\lambda$.

Suppose $x$ is a lift with all magnitudes at most $k+t-2$.
A link of residue $\rho\in\{t-1,t\}$ satisfies $x_e\le\rho$, since $\rho+k>k+t-2$.
The sum $S$ of the values on the links at a leaf is therefore at most $s$.
It is twice the value of the loop, so $S\equiv2g=s+k\pmod{2k}$.
Hence $S\le s-k<0$ at every leaf, contradicting the equation at the centre.
\end{proof}
For $k=6$ and $\lambda=4$ this is, up to orientation, the example in~\cite{AFTD}, a formally verified record that it has no congruent integer $6$-flow.
The examples can be made simple.
Replace each vertex by a sufficiently large clique and attach the links at distinct vertices.
At a leaf give one link of the clique a negative sign and the residue of the loop.
The remaining links of each clique are positive, and they realize every zero-sum boundary by nonzero residues, by~\cite[Theorem~3.1]{JLPT} for $k\ge4$ and~\cite{LTWZ} for $k=3$.
The integer in the parity condition and $\lambda(G)$ are unchanged, and summing the vertex equations over each clique turns a congruent lift into one of the original flow.

\begin{cor}\label{c:known}
Let $\varphi$ be a nowhere-zero modular $k$-flow on a signed graph $G$, satisfying the parity condition on each component.
\begin{enumerate}[label=\textup{(\roman*)}]
\item It has a congruent lift to an integer flow with $|x_e|\le M_k(2)$ on every edge that is not a bridge and with even values of magnitude at most $2k-2$ on the bridges.
\item If $k=2p+1$, all residues are $\pm p$ and $G$ is bridgeless, it has a congruent lift with all magnitudes in $\{p,p+1\}$. Moreover, if $G$ is connected, the values of magnitude $p$ can be prescribed on any two edges.
\end{enumerate}
\end{cor}
\begin{proof}
Work in each component. In (i) we have $\lambda_e\ge2$ unless $e$ is a bridge. Summing the equations over one shore of a bridge shows that its value is even.
In (ii) the interval $[-p-1,p]$ or $[-p,p+1]$ on each edge gives $\mu_e\ge p$, and each cut has at least two edges. Apply Corollary~\ref{c:cut}, with $2\cdot2p<2k$ in the case of two prescribed values.
\end{proof}
\sub{Known cases}
For $k=3$, part (i) is~\cite[Theorem~3.2]{D}, with magnitudes $1,2$ and also $4$ on bridges. On bridgeless graphs it is the theorem of Xu and Zhang~\cite{XZ} that a nowhere-zero modular $3$-flow gives a nowhere-zero integer $3$-flow.
For $k=5$ and bridgeless graphs it is the $7$-flow of~\cite[Theorem~1.7(2)]{HLLL}.
Part (ii) without prescribed values is~\cite[Theorem~A]{HLLSZ}.

For $k=6$, start from the modular $6$-flow that~\cite[Theorem~1.3]{D} supplies on a flow-admissible signed graph. It is balanced on each component.
By Theorem~\ref{t:lift} and part (i) it has a congruent lift to an integer $11$-flow, to a $9$-flow if the graph is bridgeless, to an $8$-flow if it is $3$-edge-connected and to a $6$-flow if it is $5$-edge-connected.
The bounds $11$, $9$ and $8$ in these classes were found in~\cite{D},~\cite{HLLZ} and~\cite{DNS}, the second also in the presence of bridges.
By Proposition~\ref{sharp} none of the three can be lowered for congruent lifts of an arbitrary balanced modular $6$-flow.

For general $k$, Han, Li, Lu and Luo conjectured that a flow-admissible signed graph with a nowhere-zero modular $k$-flow has a nowhere-zero integer $(k+2)$-flow. For known cases see~\cite[Conjecture~4]{EH}.
Under the parity condition Theorem~\ref{t:lift} gives a \emph{congruent} $(k+2)$-flow whenever $2\lambda(G)\ge k-1$.

\subsection{Small cuts and unit multiples}\label{s:scale}
We now seek a lift of a nowhere-zero modular $k$-flow $\varphi$ to an integer $k$-flow. We assume throughout that $G$ is connected, $k\ge3$, and \eqref{parity} holds with $\beta=0$.
A \emph{bond} is an inclusion-minimal nonempty cut. Write $\phi$ for Euler's function.

\begin{thm}\label{scale}
Suppose $\lambda\ge k-2$, or $k\ge5$ and $\lambda\ge k-3$.
If $\varphi$ has no congruent integer $k$-flow, there are $k$ pairwise anticomplete connected unbalanced shores whose cuts are doubly unbalanced bonds of weight $k-2$.
If no unit multiple of $\varphi$ lifts to an integer $k$-flow, the following bounds hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For $\lambda\ge k-2$ there are at least $k\phi(k)/2$ pairwise edge-disjoint doubly unbalanced bonds of size $k-2$.
\item For $k\ge6$ and $\lambda\ge k-3$ there are at least $k\phi(k)/2$ distinct doubly unbalanced bonds of size $k-3$ or $k-2$.
\end{enumerate}
\end{thm}
\begin{proof}
Apply Theorem~\ref{t:cost} with $F=\varnothing$, $\beta=0$ and the two representatives of magnitude less than $k$. Retain the positive terms in \eqref{eq:def}. Since $W_i\ge\lambda$ and $W_i\equiv k\pmod2$, every retained cost equals $k-2$. Its deficit is two, so at least $k$ shores remain. Each complement contains another unbalanced shore. Each cut is a bond, since its size is at most $k-2<2\lambda$ and a disconnected side would cost at least $2\lambda$.

On a cut of size $k-2$ every crossing magnitude is one. On a cut of size $k-3$ one is two and the rest are one. All are least magnitudes, giving the weight assertion. For a unit $a$, the representatives $a\hat\varphi$ show that $a\varphi$ again satisfies \eqref{parity}. Apply the first assertion to each of the $\phi(k)/2$ unit classes modulo sign.
In (i) every edge on a bond for $a\varphi$ has original residue $\pm a^{-1}$, so bonds from different classes are disjoint. Within each class disjointness follows from anticompleteness. In (ii) at least $k-4$ of the $k-3$ edges on a smaller bond have residue $\pm a^{-1}$. This is a strict majority for $k\ge6$, so each bond still determines its class. At five a cut of weights $1,2$ has no such majority.
\end{proof}

\sub{A test with nearest representatives}
Choose representatives $r_e$ of smallest absolute value, resolving ties arbitrarily, and set
\[
 T=\{v:(Br)_v/k\text{ is odd}\},\qquad
 a=\max\{0,\lfloor(k-\lambda)/2\rfloor\}.
\]
If $\lambda\ge\lfloor k/2\rfloor$, failure to lift implies
\begin{equation}\label{eq:near}
                     k\le a\min\{|T|,\nuu\}.
\end{equation}
Indeed, each positive term of \eqref{eq:def} has $W_i\le k-2$. A crossing representative that is not uniquely nearest would cost at least $\lceil k/2\rceil$, and the other links cost at least $\lambda-1$, giving at least $k-1$ in total. Thus $x^\eta$ and $r$ agree across each retained cut. Changing the internal representatives to $r$ alters the divided sum in \eqref{oddcomp} by an even integer. Hence $|T\cap R_i|$ is odd. Each $R_i$ also contains a negative cycle. Since each deficit is at most $2a$, summation gives \eqref{eq:near}.

The cardinality of $T$ is even by \eqref{parity}. For $k=5$ and $\lambda\ge2$, or $k=6$ and $\lambda\ge3$, failure therefore requires at least six vertices in $T$. For the related parity argument at six see~\cite[Corollary~3.3]{HLLL6}.
For even $k$, changing the sign on a tied link toggles both endpoints in $T$, and changing a tied loop has no effect. The minimum possible $|T|$ is the number of components of the spanning subgraph of tied links containing an odd number of vertices of the initial $T$. Each component preserves this parity, and a spanning tree moves all remaining parity to its root.

\sub{Sharpness at connectivity $k-2$}
For each class $b$ of units up to sign take a star with $k$ leaves and replace each spoke by $k-2$ parallel positive links directed out of the centre, of residue $b$.
Give each leaf a negative loop with column $2e_v$ and residue $-b$. Identify one leaf from every star to a single vertex, keeping the loops separate.
On each star the representatives $b$ and $-b$ have boundary $k(k-2)b$ at the centre and $-kb$ at each leaf before identification. The total divided by $k$ is $-2b$, so the parity condition holds.
The cuts of size $k-2$ are exactly the $k\phi(k)/2$ bundles, and all are doubly unbalanced.

Given a unit $a$, consider the star with $ab=\pm1$, and negate the lift if necessary to have $ab=1$.
At a leaf not used in the identification, let $j$ links have value $1-k$ instead of $1$ and let the loop have value $-1+ki$ with $i\in\{0,1\}$. The equation there is
\[
      -(k-2)+kj-2+2ki=0,\qquad\text{so }j+2i=1\text{ and }j=1 .
\]
At the centre the total number of links of value $1-k$ is $k-2$, whereas the $k-1$ leaves already require $k-1$ of them.
Hence no unit multiple of the flow has a congruent integer $k$-flow.

\subsection{Integer flows from the ternary theorem}
\begin{thm}\label{intflow}
Suppose $G$ satisfies \Pq3.
It admits a nowhere-zero integer $5$-flow with no values $\pm3$ and with $\pm4$ confined to bridges.
In particular it has a nowhere-zero integer $3$-flow if it is bridgeless.
\end{thm}
\begin{proof}
Theorem~\ref{t:snw} with $\beta=0$ gives a nowhere-zero modular $3$-flow. Apply Corollary~\ref{c:known}(i) with $k=3$.
\end{proof}
Magnitude four cannot be excluded, even with three disjoint frame bases.
Join a centre to three leaves by positive links and give each leaf three negative loops.
One loop at each leaf and one of the links form a basis, and there are three disjoint bases of this kind.
The leaf equations force even values on the links, and three values $\pm2$ do not sum to zero at the centre.
This is a variant of the example in~\cite[Remark after Theorem~3.2]{D}.

\begin{proof}[Proof of Theorem~\ref{t:headline}]
Corollary~\ref{fivecut} gives the first conclusion.
A flow-admissible connected graph cannot have frustration one, since summing the integer equations would force the only negative edge to have value zero.
Thus it is either balanced or has frustration at least two.
Corollary~\ref{fivecut} and Theorem~\ref{intflow} apply in both cases, also under the stated five-edge-cut hypothesis.
Under the alternative hypotheses of Theorem~\ref{smallf}, the modular flow it supplies lifts by Theorem~\ref{t:lift}.
\end{proof}

\begin{cor}[Integer boundaries]\label{c:intb}
Let $G$ be a connected, unbalanced and bridgeless signed graph satisfying \Pq3, for instance a $6$-edge-connected $2$-unbalanced one.
For every $\beta\in\Z^V$ with even sum and $\sum_v|\beta_v|\le4$ there is an $x\in\{\pm1,\pm2\}^E$ with $Bx=\beta$.

If $e$ is an edge of a $6$-edge-connected signed graph $G$ with $\ep(G-e)\ge2$, then each of $\pm1,\pm2$ is the value at $e$ of some nowhere-zero integer $3$-flow on $G$.
\end{cor}
\begin{proof}
Every ternary boundary on $G$ is compatible, so Theorem~\ref{t:snw} gives a nowhere-zero $\varphi$ with boundary $\beta$ modulo three. Lift it by Corollary~\ref{c:prescribe} with $k=3$.
For the second assertion prescribe the residue at $e$ by Corollary~\ref{pin} and the integer by Corollary~\ref{c:prescribe}.
\end{proof}

\subsection{Edge-connectivity five and vertices of odd degree}\label{s:odd}
The bound in the following case of the conjecture of Wu, Ye, Zang and Zhang~\cite{WYZZ} concerns only the number of odd-degree vertices. Loops count twice towards the degree.

\begin{thm}\label{t:odd}
Every $5$-edge-connected signed graph $G$ with $\ep(G)\ne1$ and at most twelve vertices of odd degree has a nowhere-zero integer $3$-flow. In particular the conclusion holds under the same degree and connectivity bounds for every flow-admissible signing.
\end{thm}

We give a proof without computation up to six odd-degree vertices. For the full result only the final check on $5$-regular graphs of orders $8$, $10$ and $12$ uses a computer. The difficulty in adapting the reductions of Lu, Tian and Wu~\cite[Section~3]{LTW} is that a lift can lower frustration from three to one. We keep track of every switching with three negative edges.

\sub{Splitting off links}
At a vertex $s$ take two links with columns $b_1,b_2$ having positive entries at $s$. Their \emph{lift} replaces them by the edge with column $b_1-b_2$. It joins the other ends and has the product of the two signs, possibly giving a loop. If the first edge is instead a negative loop, the same rule reverses the sign of the second link. A flow on the new graph pulls back by giving the two old edges opposite values.

Call a pair of links at $s$ \emph{admissible} if after its lift every cut separating two vertices other than $s$ still has size at least five. In a $5$-edge-connected loopless graph with $d(s)\ge5$, the graph on the links at $s$ joining admissible pairs is connected or consists of an isolated vertex and a balanced complete bipartite graph~\cite[Corollary~5.2]{Assem}. We also use the following form of Mader's theorem.

\begin{lem}[Mader~\cite{Mader}]\label{mader}
Let $s$ have at least four incident links in a connected graph, none of them a bridge. Some pair can be lifted preserving the minimum size of a cut separating $x$ and $y$ for all distinct $x,y\ne s$.
\end{lem}

\begin{proof}[Proof of Theorem~\ref{t:odd}]
A flow-admissible graph cannot have frustration one. By Theorem~\ref{t:lift} it suffices to find a nowhere-zero modular $3$-flow. Fix the bound on the number of odd-degree vertices to be six or twelve, and choose a counterexample to the modular assertion minimizing $|V|+|E|$. On one vertex the negative loops, if any, number at least two, so one can give them signs of sum zero modulo three. Positive loops are free. Thus $|V|\ge2$.

\sub{Signatures}
Call the set of negative edges after any switching a \emph{signature}. No signature has size one, since in a balanced graph a nonempty signature is a cut. Distinct signatures of size three are disjoint. Indeed, their symmetric difference is a nonempty cut of even size at most six, hence of size six.

If a lift leaves frustration one, switch the resulting graph to a single negative edge and undo the lift. The negative count increases by two if both restored edges are negative and is unchanged otherwise. It follows that both edges belong to a common signature of size three. Call pairs in such signatures \emph{forbidden}.

\sub{Loops and contractions}
A positive loop can be deleted. A negative loop lies in at most one signature of size three, so among the at least five links at its vertex there is one with which it forms no forbidden pair. Lifting the loop with this link preserves cuts and degree parities and avoids frustration one, contradicting minimality.

Nor can a connected subgraph on at least two vertices be switched positive and be $\Z_3$-connected. Contract it in that switching, retaining all other internal edges as loops. Every cut of the quotient was a cut of $G$, and the parity at the new vertex is the parity of the number of odd-degree vertices contracted. A signature of size one in the quotient would give one in $G$. A flow on the quotient extends since the residual target on the contracted vertices has sum zero, as in Lemma~\ref{l:contract}. In particular parallel links have opposite signs, since two positive parallel links realize every zero-sum target on their ends.

\sub{Degrees above six}
At a vertex of degree at least seven the graph of admissible pairs has a component of order greater than three. Forbidden pairs form disjoint cliques of order at most three, so some admissible pair is not forbidden. Its lift leaves at least five links at the vertex, preserves all degree parities and contradicts minimality.

\sub{Splitting a vertex of degree six}
Let $d(s)=6$. Any admissible first pair extends to a complete splitting that removes $s$ and leaves a $5$-edge-connected graph. Indeed, a bridge at $s$ after the first lift would separate two vertices other than $s$. Apply Lemma~\ref{mader} at degree four and suppress $s$ at degree two. The remaining degrees are unchanged. If the final graph has frustration one, switch to one negative edge and extend this switching to $s$ with at most three negative links there. At most one pair was entirely negative. Restoring the pairs therefore gives a signature of size three containing a chosen pair. Thus a complete splitting avoiding all forbidden pairs suffices.

Unless some signature consists of three links at $s$, there is at most one forbidden pair there. Two such pairs would come from distinct signatures whose union is a six-edge cut meeting $\delta(s)$ in four links. Its symmetric difference with $\delta(s)$ would be a four-edge cut. The graph of admissible pairs at degree six is connected by~\cite[Corollary~5.2]{Assem}, since the disconnected alternative has odd order. If there is one forbidden pair, start with an admissible pair meeting it in just one link. Otherwise start with any admissible pair. Completing the splitting contradicts minimality.

Hence there is a signature $N_s\subseteq\delta(s)$ of size three. Its complement in $\delta(s)$ is another such signature, by switching at $s$. There cannot be a second vertex $t$ of degree six. Indeed, its triple $N_t$ differs from both triples at $s$ since there are no three parallel links. Thus $N_t$ misses $\delta(s)$, and $N_s\cup N_t$ is a six-edge cut. Its shore avoiding $s$ receives exactly the links of $N_s$ from $s$. Both sides contain vertices other than $s$, since $N_t$ crosses. In any complete admissible splitting a pair within $N_s$ would reduce this cut to size at most four. Consequently every pair joins the two triples at $s$ and none is forbidden, again a contradiction.

\sub{The last possible vertex of degree six}
Switch to $N_s$. Every link of $H=G-s$ is now positive, so $H$ is simple by the exclusion of same-sign parallel links. All its vertices have degree five in $G$, so $|V(H)|\le12$. We first show that
\[
                  d_G(X)\ge8\qquad (X\subseteq V(H),\ 2\le |X|\le6).
\]
For $|X|\le4$ use simplicity. A violation on five or six vertices requires at least nine or twelve internal edges, respectively. In either case there is a wheel with four rim vertices. On five vertices at most one edge is missing. On six, delete a vertex leaving at most one missing edge, unless the missing edges form a perfect matching, in which case the neighbours of any vertex form the rim.

Such a positive wheel is $\Z_3$-connected. Given any zero-sum target, orient the rim cyclically and change the sign of the rim value at every vertex with target zero. If the number of changes is odd, add a change at one remaining vertex. Choose the overall sign so that at this extra vertex the rim contribution differs from its target. Now the residual target at each rim vertex is nonzero and determines the spoke value. The hub equation follows by summation. The contraction argument excludes this wheel.

An inadmissible pair has both outside ends in some nonempty proper $X\subset V(H)$ with $d_G(X)\le6$, since only a cut containing both links can decrease. If $j$ links from $s$ enter $X$, then
\[
                5\le d_G(V(H)\setminus X)=d_G(X)+6-2j,
\]
so $j\le3$. If $j=3$, both parts have cut size at most six. Both contain at least two vertices by the multiplicity bound, contradicting the preceding estimate on the smaller part. Thus $j=2$.

If two inadmissible pairs share a link, their witnesses $X,Y$ intersect. Submodularity gives $d_G(X\cup Y)\le6+6-5=7$. Exactly three links from $s$ enter the union, so its complement in $H$ has the same cut size. The same smaller-part argument gives a contradiction. Thus the inadmissible pairs form a matching.

Between the two triples choose a perfect matching avoiding these pairs, possible in $K_{3,3}$ minus a matching. Lift all three pairs and remove $s$. For any cut of $H$, consider the side receiving at most three links from $s$. At most one pair has both outside ends on that side. Its cut size in $G$ therefore drops by zero or by two, in the latter case just as in a single admissible lift. The resulting graph is $5$-edge-connected. Both triples at $s$ are signatures and every other triple signature is disjoint from them. Hence no forbidden pair was used. This rules out degree six.

\sub{The regular graphs}
All vertices now have degree five, so their number is even and lies between four and the chosen bound. On at most six vertices, a balanced graph would be simple after switching positive, hence $K_6$, which contains the excluded wheel. If the independence number is at most two, apply Wang, Lu and Miao~\cite[Theorem~1.3]{WLM}, since $\ep(G)\ge2$. Otherwise an independent triple needs at least three neighbours by the multiplicity bound. It sends all fifteen edges to the other three vertices. The multiplicities are $2,2,1$ at each end. The single links form a perfect matching, and the doubled pairs form a six-cycle. Give the singles arbitrary signs and orient the cycle cyclically. Each opposite-sign pair can contribute either signed unit at its tail and zero at its head, since its columns are $e_u-e_v,e_u+e_v$ up to sign. Cancel the single-link contribution at each tail. This finishes the proof for the bound six.

For orders $8$, $10$ and $12$, Appendix~\ref{checks} verifies the existence of a nowhere-zero modular $3$-flow for every remaining graph, completing the proof.
\end{proof}

\subsection{Choosing a fractional lift}\label{frac}
In Sections~\ref{s:two} and~\ref{more} we return to auxiliary systems with half-edges, and the target is specified only modulo $q$.
If $Ba$ represents it, we can choose the integral right-hand side $h$ in the coset $Ba+qB\Z^E$ before rounding.
The next lemma makes this choice so that $BX=h$ has a solution near the centre of the box. We allow real translates for the induction in Proposition~\ref{p:fracShore}.
The final sign condition settles ties when a coordinate reaches an endpoint.

The proof follows the minimization method of~\cite{J}.
Its first step gives equal leverage scores to the columns, a scaling related to Barthe's work on the Brascamp--Lieb inequality~\cite{Ba}.
We compute inverses in independent rows of $B$ over $\R$.
For $h$ in the column space the equations in those rows determine the others.
\begin{lem}[An extremal choice of lift]\label{l:lift}
Let $q\ge1$ be an integer, $r>0$, $m=|E|$, $\rho=m/r$ and suppose
\begin{equation}\label{strict}
 |A|<\rho\,r(A)\qquad(\varnothing\ne A\subsetneq E).
\end{equation}
Let $L$ be a positive integer, $a\in\R^E$ and $w$ a vertex vector with $w^\tr b_e\ne0$ for every $e$. There are $h\in Ba+qB\Z^E$ and $X\in\R^E$ with $BX=h$ and
\begin{equation}\label{margin}
  \left|X_e-\frac L2\right|\le\frac{q}{2\rho}\qquad(e\in E).
\end{equation}
If $a$ is integral then so is $h$. At equality in \eqref{margin} the sign of $X_e-L/2$ is the sign of $w^\tr b_e$.
\end{lem}

\begin{proof}
\sub{Equal leverage scores}
There are positive $c_e$ such that, with $C=\operatorname{diag}(c_e)$ and $M=BCB^\tr$ in independent rows,
\begin{equation}\label{lever}
 c_e b_e^\tr M^{-1}b_e=1/\rho\qquad(e\in E).
\end{equation}
To see this, minimize the function
\[
      \log\det\bigl(B\operatorname{diag}(\exp t_e)B^\tr\bigr)
            -\rho^{-1}\sum_e t_e
\]
on $\sum_e t_e=0$.
Order the coordinates so that $t_1\ge\cdots\ge t_m$ and write $[i]$ for the first $i$ columns in this order.
The greedy basis contains $r([i])$ of these columns for each $i$.
Summation by parts gives its weight minus $\rho^{-1}\sum_e t_e$ as
\[
     \sum_{i<m}(t_i-t_{i+1})(r([i])-i/\rho).
\]
For $m>1$ this is at least a fixed positive multiple of $t_1-t_m$ by \eqref{strict}, since there are only finitely many nonempty proper sublists.
Cauchy--Binet bounds the objective below by this difference, as the greedy minor is a nonzero integer.
On the zero-sum hyperplane the range $t_1-t_m$ tends to infinity with $\|t\|$, so a minimum exists.
The case $m=1$ is immediate.
Translation by a constant vector preserves the objective, so all partial derivatives vanish at the minimum.
Differentiation gives \eqref{lever} with $c_e=\exp t_e$.

\sub{Choosing the target}
Set $z=h-(L/2)B\one$.
Over the discrete translate $Ba+qB\Z^E$ minimize $z^\tr M^{-1}z$, and among minimizers maximize $w^\tr h$ in the original coordinates.
There are finitely many minimizers.
Put $X=(L/2)\one+CB^\tr M^{-1}z$.
Then $BX=h$.
Comparing $h$ with $h\mp qb_e$ gives
\[
 0\le q^2 b_e^\tr M^{-1}b_e\mp2q b_e^\tr M^{-1}z.
\]
This gives \eqref{margin}. At the upper endpoint $h-qb_e$ is another minimizer, so $w^\tr b_e>0$. The lower endpoint is symmetric.
\end{proof}

\sect{Two frame bases and group connectivity modulo five}\label{s:two}
Jaeger, Linial, Payan and Tarsi~\cite[Theorem~3.1]{JLPT} proved that two edge-disjoint spanning trees give $\Gamma$-connectivity for every finite abelian group of order at least four. The following extension to signed graphs uses all four nonzero residues modulo five. In the terminology of Lemma~\ref{l:contract}, we call an $\F_5^*$-universal list \emph{universal over five}.

\begin{thm}\label{t:five}
Every signed graph with two disjoint frame bases is $\Z_5$-connected.
\end{thm}
\begin{proof}
A \emph{circuit} is a minimally dependent set of labelled columns.
We reduce the two-basis assertion to a statement about $2r-2$ links of rank $r$.
If a proper sublist of rank $k\ge3$ has $2k-2$ links, we split it off and apply induction.
After the rank-three case, the remaining graph is connected with minimum degree at least three and no circuit of size at most four.
A direct reduction handles a pair of parallel links with three exterior links.
In the remaining cases Lemma~\ref{l:lift} places a real solution near the centre of $[0,3]^E$.
The cut bounds then exclude every obstruction in Lemma~\ref{l:round}.

Universality over five is preserved by nonzero rescaling of columns and invertible row operations.
More generally, applying a linear map to all columns preserves universality in their image, since we can choose a preimage of the target and project the resulting solution.

\sub{A simultaneous induction}
Consider two assertions. In both, zero columns may simply be omitted.
\begin{itemize}\setlength{\itemsep}{3pt}\setlength{\topsep}{3pt}
\item $\mathcal B(r)$ says that any rank-$r$ list of signed incidence columns containing two disjoint bases is universal over five. We allow half-edges.
\item $\mathcal L(r)$, for $r\ge3$, says that a rank-$r$ list consisting entirely of links is universal over five if it has $2r-2$ columns and satisfies
\begin{equation}\label{sparse}
 |A|\le1\quad(r(A)=1),\qquad
 |A|\le2r(A)-2\quad(r(A)\ge2).
\end{equation}
\end{itemize}
For each $r$ prove $\mathcal L(r)$ first, then $\mathcal B(r-1)$.
Start with $\mathcal B(0)$ and $\mathcal B(1)$, which follow from the empty list and the fact that two nonzero summands realize every field element.
A circuit of size at most four is universal on its span.
Indeed the multiples of its unique dependence vary each coordinate, so at most four of the five choices are forbidden.

\sub{From the link assertion to the basis assertion}
Keep two disjoint bases of rank $r-1$ and give any extra columns arbitrary nonzero coefficients.
Rescale each column with a single nonzero entry (a negative loop or a half-edge at $v$) to $e_v$, then replace all such columns by links $e_v-e_*$ to one new vertex $*$.
Dropping the new row recovers the original list.
The lifted rank is at most $r$, and there are $2r-2$ links.
Choose a minimal nonempty sublist $A$ satisfying one of
\[
 \bigl(r(A)\le2,\ |A|>r(A)\bigr),\qquad
 \bigl(r(A)\ge3,\ |A|\ge 2r(A)-2\bigr).
\]
Such a list exists by the total count.
In small rank it is a circuit.
Otherwise it has exactly $2r(A)-2$ columns.
Indeed the list is dependent, and deleting an element of a circuit preserves the rank, so an excess over $2r(A)-2$ would contradict minimality.
Every proper sublist satisfies \eqref{sparse} by the same minimality.
Apply $\mathcal L(r(A))$ and project back.
This produces a universal sublist of positive rank.
In the quotient by this sublist, the image of each original basis spans the quotient, since the removed columns have zero image.
Choosing a basis from each image gives two disjoint bases of smaller rank.
Apply induction and Lemma~\ref{l:contract} with $\Lambda=\F_5^*$.

\sub{Reducing the link assertion}
If some proper $A$ has rank $k\ge3$ and $|A|=2k-2$, it is universal by $\mathcal L(k)$.
In the quotient the remaining $2(r-k)$ columns partition into two bases, since \eqref{sparse} for $A\cup Y$ gives $|Y|\le 2(r(A\cup Y)-k)$ for all remaining $Y$.
Use Lemma~\ref{l:contract}, Edmonds' partition theorem and $\mathcal B(r-k)$.
This uses only assertions already proved.

\noindent
It remains to prove $\mathcal L(r)$ when every nonempty proper $A$ satisfies
\begin{equation}\label{minimal}
 |A|\le r(A)\quad(r(A)\le2),\qquad
 |A|\le2r(A)-3\quad(r(A)\ge3).
\end{equation}
At rank three we have a four-element circuit.
Suppose $r\ge4$.
Discard isolated vertices.
The graph is connected, since every nonempty proper sublist has $2r(A)-|A|\ge1$, with equality only for a single column.
Two or more components would therefore have total deficiency greater than two at this rank.
Deleting a vertex drops rank by at least one by \eqref{rank}.
If its degree were at most two, the remaining list would have at least $2r-4$ links, whereas \eqref{minimal} allows at most $2r-5$.
Thus the minimum degree is at least three.
There is no circuit of size at most four by \eqref{minimal}.
In particular there are no like-signed parallel edges, no balanced triangles or balanced quadrilaterals, and no two digons sharing a vertex.
A digon is a pair of parallel links, here necessarily of opposite signs.

\sub{Small ranks}
If the graph is balanced, then $n=|V|=r+1$ and $2(2r-2)\ge3(r+1)$ gives $r\ge7$. In the unbalanced case $n=r$. We show that $n\ge7$ unless a digon has exactly three exterior links.

Suppose $uv$ is a digon.
No other $u$--$v$ path of length two or three can exist, since closing it with one of the two links gives a balanced short cycle.
Thus the exterior neighbour sets at $u,v$ are nonempty, disjoint and have no edges between them.
There are at least three exterior links in total, since the remaining $n-2$ vertices support at most $2(n-2)-3$ edges for $n\ge5$ by \eqref{minimal}.
For $n=4$ the two remaining vertices support at most two links and, being in the two distinct neighbour sets, must be nonadjacent.
They cannot have degree three.

For $n=5,6$ the exterior neighbours are distinct, since digons cannot meet.
If the two sets exhaust the exterior, each set needs at least three vertices to provide degree three.
A second digon within a set would give a balanced triangle through its common neighbour.
If a vertex is left over, necessarily $n=6$ and the sets have sizes one and two.
The vertex in the singleton set then needs a digon to the leftover vertex to attain degree three.
This last possibility is covered by the three-edge reduction below.

If the graph is simple, any edge has at most one common neighbour at its ends.
Otherwise two triangles sharing that edge are negative and their symmetric difference is a balanced quadrilateral.
Consequently $d(u)+d(v)\le n+1$ on every edge.
For $n=4$ this contradicts minimum degree three.
For $n=5$ it forces all degrees to be three, contrary to the degree sum $4n-4$.
At $n=6$ it bounds the maximum degree by four and hence forces degrees $4,4,3,3,3,3$ with the two vertices of degree four nonadjacent.
They share four neighbours.
Among three length-two paths between them two have the same sign product, again a contradiction.

\sub{A digon with three exterior links}
Suppose a digon $uv$ has precisely three exterior links, two at $v$ and one at $u$, after relabelling.
Let their outside ends be $a,b,c$ respectively.
They are distinct by the short-circuit exclusions.
Thus $n\ge5$.
Write the five columns, up to sign, as
\[
 e_v-e_u,\quad e_v+e_u,\quad e_v+\xi e_a,\quad e_v+\zeta e_b,\quad e_u+\theta e_c
 \qquad(\xi,\zeta,\theta\in\{\pm1\}).
\]
Remove $u,v$ and all five links. Add the single link $e'=\xi e_a-\zeta e_b$.

\begin{center}
\begin{minipage}{\linewidth}\centering
\begin{tikzpicture}[scale=.94,every node/.style={font=\small},line width=.85pt,draw=ink]
\coordinate (V) at (1.55,0);\coordinate (U) at (3.55,0);
\coordinate (A) at (0,0.86);\coordinate (B) at (0,-0.86);\coordinate (C) at (5.1,0);
\draw (A)--node[above,sloped] {$t$}(V)--node[below,sloped] {$-t$}(B);
\draw[sea] (V) to[bend left=36] node[above] {$x$} (U);
\draw[rust,dashed] (V) to[bend right=36] node[below] {$y$} (U);
\draw (U)--node[above] {$z$}(C);
\foreach \pos/\lab/\side in {V/v/below,U/u/below,A/a/left,B/b/left,C/c/right}
{\fill[ink] (\pos) circle(2pt) node[\side=2pt] {$\lab$};}
\draw[->,muted,thick] (6.0,0)--(7.25,0);
\draw[sea,thick] (8,0.86)--node[right] {$t\,e'$}(8,-0.86);
\fill[ink] (8,.86) circle(2pt) node[left=2pt] {$a$};
\fill[ink] (8,-.86) circle(2pt) node[left=2pt] {$b$};
\fill[ink] (10,0) circle(2pt) node[above=2pt] {$c$} node[below=2pt] {$\theta z$};
\end{tikzpicture}
\captionof{figure}{Replacing the digon by a link $e'$ between $a$ and $b$. The contribution $\theta z$ at $c$ is fixed before the smaller system is solved.}\label{fig:digon}
\end{minipage}
\end{center}

For a target $\beta$, first fix the contribution at $c$ as in Figure~\ref{fig:digon}.
Choose $z\in\F_5^*$ with $\beta_u-z\ne\pm\beta_v$.
At most two nonzero choices are forbidden.
Subtract $\theta z$ at $c$.
Any nonzero solution on the new graph, with value $t$ on $e'$, extends by taking values $t,-t$ on the links to $a,b$ and solving
\[
 x+y=\beta_v,\qquad -x+y=\beta_u-z.
\]
Both $x$ and $y$ are nonzero. The choice at $c$ imposes no condition on $t$.

The reduced list has $2(n-2)-2$ links.
For a subset $Y$ of rank $j$ containing $e'$, replace $e'$ by \emph{only the two exterior links at $v$}.
The resulting old set is proper and has $|Y|+1$ links.
Its rank is at most $j+1$ since the difference of those two columns is $e'$.
Thus \eqref{minimal} gives $|Y|\le1$ if $j=1$ and $|Y|\le2j-2$ if $j\ge2$.
Subsets avoiding $e'$ satisfy \eqref{sparse} directly.
Applying the count to the entire reduced list forces its rank to be $n-2$, so every target on its vertices belongs to its span.
Apply $\mathcal L(n-2)$ and extend as above.

\sub{The remaining cuts}
We may now assume $n\ge7$ in the unbalanced case.
Every proper set $R$ of at least three vertices supports at most $2|R|-3$ links by \eqref{minimal}.
A two-vertex set containing a negative cycle supports a digon.
If both shores of a cut contain a negative cycle, adding the two internal bounds and subtracting from $2n-2$ gives a cut of size at least four, except possibly a digon shore with three exterior links.
That case has just been resolved.

\sub{Rounding with only $2r-2$ links}
We finish $\mathcal L(r)$ in the remaining case. By \eqref{minimal}, every nonempty proper sublist has density strictly below
$\rho=(2r-2)/r$. Indeed for rank $j\ge3$ its density is at most $2-3/j<2-2/r$, and for smaller ranks it is at most one. Choose an integral $a$ with
\[
 Ba\equiv\beta-B\one\pmod 5.
\]
Such an $a$ exists since $\beta$ is in the column space modulo five.
Choose $w$ outside the finitely many hyperplanes $w^\tr b_e=0$ and apply Lemma~\ref{l:lift} with $L=3$ and $q=5$.
The resulting $X$ is at distance at least
\begin{equation}\label{amargin}
 \gamma=\frac12\left(3-\frac5\rho\right)=\frac{r-6}{4(r-1)}
\end{equation}
from either end of $[0,3]$. If the graph is balanced, Lemma~\ref{l:round} rounds it immediately. Otherwise $r=n\ge7$.

If rounding fails, the $\ell\ge2$ components $R_i$ of Lemma~\ref{l:round} each have cut size at least four, since the complement of each contains another unbalanced component.
Each contains at least two internal links, as there are no loops.
These components are anticomplete, so their internal edges and all their outgoing cuts are disjoint.
Consequently
\[
  2n-2\ge6\ell,\qquad
  D(\eta)\ge4\gamma\ell
    =\ell-\frac{5\ell}{n-1}\ \ge\ \ell-\frac53\ >\ \ell-2 .
\]
This contradicts \eqref{obstr}.
Hence $By=h$ for an integral $y\in[0,3]^E$, and $y+\one$ realizes $\beta$ with nonzero entries.
This completes the simultaneous induction.
\end{proof}

\sub{Integer five-flows}
At connectivity two the parity of the cut costs gives the following consequence.

\begin{cor}\label{c:bridgefive}
On a bridgeless signed graph with $\nuu\le4$, every nowhere-zero modular $5$-flow has a congruent integer $5$-flow. In particular such a graph has a nowhere-zero integer $5$-flow if it contains two disjoint frame bases.
\end{cor}
\begin{proof}
Work in each component. The parity condition is automatic. In \eqref{eq:near} we have $a\le1$, so a failed lift requires five pairwise anticomplete negative cycles. Theorem~\ref{t:five} supplies a modular flow for the last assertion.
\end{proof}

More generally, with two disjoint frame bases, Corollary~\ref{c:known}(i) lifts a nowhere-zero modular $5$-flow to an integer $9$-flow with magnitude seven excluded and eight confined to bridges. Thus a bridgeless graph has an integer $7$-flow. For $\lambda\ge3$, Theorem~\ref{scale}(i) gives a nowhere-zero integer $5$-flow unless there are ten pairwise edge-disjoint doubly unbalanced bonds of size three.

\begin{cor}\label{fourfive}
Every $4$-edge-connected $2$-unbalanced signed graph is $\Z_5$-connected.
Every nowhere-zero modular $5$-flow on a $4$-edge-connected signed graph has a congruent integer $5$-flow, in which one can prescribe either representative on any one edge, or the representatives of least magnitude on any two edges.
\end{cor}
\begin{proof}
Use Proposition~\ref{cuttest} for $q=2$ disjoint frame bases, omitting the initial $2$ on the right of \eqref{exactcut}.
Every proper set contributes at most zero, as does $V$ since $\ep(G)\ge2$.
Apply Theorem~\ref{t:five}.
The second assertion is Corollary~\ref{c:prescribe} with $k=5$ and $\beta=0$, since the prescribed magnitudes have sum at most four.
\end{proof}
Li, Luo, Ma and Zhang~\cite[Theorem~4.1(i)]{LLMZ} proved group connectivity under the first hypothesis of Corollary~\ref{fourfive} for groups of order four or at least six. The corollary settles their question for the remaining order five. For balanced graphs two disjoint spanning trees suffice~\cite{NW61,T61,JLPT}, so the combined result covers every $4$-edge-connected flow-admissible signed graph. Raspaud and Zhu~\cite{RZ} proved existence of an integer $4$-flow in this class. Here we can retain the prescribed residues modulo five.

\begin{cor}[Integer boundaries]\label{c:intb5}
Let $G$ be a $4$-edge-connected $2$-unbalanced signed graph. For every $\beta\in\Z^V$ with even sum and $\sum_v|\beta_v|\le8$ there is an $x\in\Z^E$ with $Bx=\beta$ and $1\le|x_e|\le4$ for all $e$.
\end{cor}
\begin{proof}
Take a nowhere-zero vector over $\Z_5$ with boundary $\beta$ modulo five and lift it by Corollary~\ref{c:prescribe}.
\end{proof}

\sub{One forbidden value per coordinate}
Write two disjoint frame bases in independent rows as $B_1,B_2$ and set $N=B_1^{-1}B_2$ over $\F_5$. For any $c\in\F_5^r$, Theorem~\ref{t:five} on their union gives $B_1y+B_2x=-B_1c$ with $x,y$ nowhere zero. Thus $x$ and $Nx+c=-y$ are nowhere zero, a case of Jaeger's problem~\cite{AT}. To forbid values $a,b$ at input and output, replace $c$ by $Na+c-b$ and use $x+a$ as input.

\sect{An even subgraph and Bouchet's conjecture}\label{bouchet}
Bouchet~\cite{B} conjectured that every flow-admissible signed graph admits a nowhere-zero integer $6$-flow. The general bound fell from eleven~\cite{D} to nine~\cite{HLLZ} and eight~\cite{EH}. Nurse~\cite{N} proved the conjecture for cyclically $5$-edge-connected cubic graphs. Han, Li, Lu and Luo give a proof of the full conjecture in their preprint~\cite[Theorem~1.1]{HLLL6}. We ask which prescribed residues lift to an integer $6$-flow.

DeVos et al.~\cite[Theorem~1.3]{D} supply a balanced nowhere-zero modular $6$-flow on each flow-admissible component. By the Chinese remainder theorem this amounts to a pair $(C,z)$ as below. Here $C$ is identified with its edge set, and \emph{even} means even degree at every vertex.

\begin{thm}[Even subgraph criterion]\label{t:even}
Let $G$ be $3$-edge-connected and let $C$ be an even subgraph containing an even number of negative edges.
Let $z$ be a ternary flow nonzero on $E\setminus C$.
Put $Z=\{e\in C:z_e\ne0\}$.
Call a connected unbalanced proper shore $R$ \emph{exceptional} if its cut consists of
\begin{enumerate}[label=\textup{(\roman*)}]
\item two edges of $Z$ and one edge outside $C$, or
\item four edges of $Z$.
\end{enumerate}
If there are no six pairwise anticomplete exceptional shores, then there is a nowhere-zero integer $6$-flow
\[
                        x\equiv 3\one_C+4z\pmod6 .
\]
\end{thm}
\begin{proof}
The residue reduces to $\one_C$ modulo two and to $z$ modulo three, and is balanced by the parity hypothesis on $C$. On $E\setminus C$, $C\setminus Z$ and $Z$ its values are respectively $\pm2$, $3$ and $\pm1$, of weights $2,3,1$. Every cut meets $C$ evenly, so its weight is even and at least four. Weight four occurs precisely for the two patterns above. If the lift fails, Theorem~\ref{scale} with $k=6$ and $\lambda\ge3$ gives six pairwise anticomplete unbalanced shores of weight four, a contradiction.
\end{proof}

\begin{cor}\label{ordinarydelete}
Let $G$ be $3$-edge-connected and let $C$ be an even subgraph with an even number of negative edges.
If every component of $G-C$ with an edge admits a nowhere-zero ternary flow, then $G$ has a nowhere-zero integer $6$-flow with magnitude three on $C$ and two or four elsewhere.
In particular, it suffices to impose \Pq3 separately on those components.
\end{cor}
\begin{proof}
Combine the ternary flows and extend by zero on $C$.
Then $Z=\varnothing$, so there are no exceptional shores in Theorem~\ref{t:even}.
The residues fix the stated magnitudes.
Under \Pq3, Theorem~\ref{t:snw} supplies the required component flows.
\end{proof}

\begin{cor}[Few anticomplete negative cycles]\label{nu2}
Every flow-admissible signed graph $G$ with $\nuu(G)\le2$ has a nowhere-zero integer $6$-flow.
A $3$-edge-connected flow-admissible signed graph has one unless it has six pairwise anticomplete connected unbalanced shores, each bounded by a cut of size three or four.
\end{cor}
\begin{proof}
Work in one connected component and take the pair $(C,z)$ supplied by~\cite[Theorem~1.3]{D}.
For the modular flow $3\one_C+4z$, every cut has even weight at least two.
In \eqref{eq:def} a positive term is at most four for a cut of weight two and at most two for a cut of weight four.
If there are $a$ and $b$ such cuts, respectively, failure requires $4a+2b\ge12$, so that $a+b\ge3$.
Thus at least three pairwise anticomplete shores contain negative cycles, impossible when $\nuu\le2$.
For the second assertion, apply Theorem~\ref{t:even} to the same pair.
\end{proof}
For $3$-edge-connected graphs a statement of this kind is also~\cite[Corollary~3.4]{HLLL6}.

\subsection{Prescribing zeros and solving on a quotient}
We can exclude a cut from the two exceptional patterns by forcing $z$ to vanish on one of its edges in $C$.
Fix a set $P\subseteq C$ on which $z$ must vanish.
Project modulo the span of the columns of $C-P$ over $\F_3$.
In each balanced component of $(V,C-P)$ switch a spanning tree positive and identify the vertices.
Drop all rows of the unbalanced components.
Let $H$ be the list of images of the edges outside $C$ in this quotient.
A link with exactly one end among the dropped rows becomes a half-edge, and one with both ends there becomes a zero column.
A zero column can receive either sign.
When $P$ consists of the marks in Section~\ref{families}, we call $H$ the \emph{marked quotient}.

\begin{prop}\label{quot}
There is a ternary flow $z$ nonzero off $C$ and zero on $P$ if and only if the nonzero columns of $H$ have a signed sum zero.
In particular, \Pq3 for $H$ suffices.
In that case there is a fixed union of two frame bases of $H$ such that all other edges of $E\setminus C$ may be assigned signs before solving.
\end{prop}
\begin{proof}
Necessity follows by projection.
Given the signed sum in the quotient, cancel the residual vector using the columns of $C-P$.
For the last assertions apply Theorem~\ref{t:snw} in the quotient.
The proof there uses only the support bound of two and applies equally to half-edges.
\end{proof}

For such a flow $z$, the cuts of exceptional shores in Theorem~\ref{t:even} avoid $P$ and satisfy
\begin{equation}\label{pattern}
       (|\delta(R)|,|\delta(R)\cap C|)\in\{(3,2),(4,4)\}.
\end{equation}

\sub{Prescribing the parity of the support}
For comparison, in an ordinary plane graph one can sometimes prescribe the parity of the support of $z$ directly. Let $H$ be a connected simple subcubic plane graph and let $T$ be an even set of vertices of its dual $H^*$. Choose a $T$-join $P$ in $H^*$, that is, an edge set with odd-degree set $T$. Sign the corresponding edges of $H$ positive and the others negative. Then $H^*$ has a ternary flow whose support has odd-degree set $T$ if and only if this signing avoids the seven subgraphs of Li and Wang~\cite[Fig.~1]{LW} up to switching.

Indeed, orient dual links from left to right across the oriented primal edges. For a circular $3$-colouring $c$ in $\Z_6$, the difference across a positive edge is $2,3$ or $4$ and across a negative edge is $0,\pm1$. Thus $y=\nabla c-3\one_P$ has representatives $0,\pm1$. Its dual boundary vanishes modulo three and equals $\one_T$ modulo two. Conversely, represent the ternary flow by $y$ with entries $0,\pm1$. Then $y+3\one_P$ has zero dual boundary modulo six and hence integrates to a colouring, since facial walks generate the cycle space. Apply~\cite[Theorem~1.2]{LW}. This controls support parity alone. Proposition~\ref{quot} enforces the individual nonzero constraints needed here.

\sect{Cubic expansions with negative triangles}\label{families}
Let $G_0$ be a simple $3$-vertex-connected graph.
Replace each vertex $v$ of degree $d$ by a cycle $F_v$ in one of two ways.
Use a cycle of length $d$ and attach one incident link at each vertex, or use a cycle of length $d+2$ with positions $0,1,\ldots,d+1$, add the chord $02$ and attach one link at each position except $0,2$.
The attachment order is arbitrary.
The resulting graph $G$ is cubic.
Its $2$-factor $F=\bigcup_v F_v$ leaves a perfect matching consisting of the chords and the \emph{external links} inherited from $G_0$.

At a chorded cycle write $T_v$ for the triangle $012$.
Its two edges of $F_v$ leading out of the triangle are $23$ and $(d+1)0$.
We prescribe a ternary zero by marking one of these edges as in Proposition~\ref{quot}.
We may also \emph{toggle} $T_v$, replacing $01,12$ by $02$ in the even subgraph (Figure~\ref{fig:toggle}).
If $T_v$ is negative, toggling it reverses the parity of the number of negative edges.

\begin{center}
\begin{minipage}{\linewidth}\centering
\begin{tikzpicture}[scale=.91,every node/.style={font=\small},line width=.87pt]
\foreach \shift in {0,7.0}{
\begin{scope}[shift={(\shift,0)}]
\foreach \i in {0,...,5}{\coordinate (v\i) at ({150-60*\i}:1.15);}
\foreach \i in {1,3,4,5}{\draw[muted] (v\i)--({150-60*\i}:1.64);}
\draw[sea,line width=1.55pt] (v3)--(v4)--(v5)--(v0);
\draw[sea,line width=1.55pt,dashed] (v2)--(v3);
\ifdim\shift pt=0pt
\draw[sea,line width=1.55pt] (v0)--(v1)--(v2);
\draw[rust,line width=.72pt] (v0)--(v2);
\else
\draw[rust,line width=.72pt] (v0)--(v1)--(v2);
\draw[sea,line width=1.55pt] (v0)--(v2);
\fi
\foreach \i/\pos in {0/left,1/above right,2/right,3/below,4/below right,5/below}{
\fill[ink] (v\i) circle(2pt) node[\pos=2pt] {$\i$};}
\end{scope}}
\draw[->,muted] (2.15,0)--node[above] {$\triangle\, E(012)$} (4.85,0);
\end{tikzpicture}
\captionof{figure}{Toggling the triangle at a degree-four vertex of the base graph. Thick lines belong to the even subgraph. The dashed edge $23$ is one of the two cycle edges leaving the triangle.}\label{fig:toggle}
\end{minipage}
\end{center}

\begin{lem}\label{expansioncut}
The graph $G$ is $3$-edge-connected.
Let $C$ and $z$ be as in Theorem~\ref{t:even}, with $C$ obtained by toggling some of the triangles in $F$.
In any family of at least two pairwise anticomplete exceptional shores, each member contains a negative triangle $T_v$ for which both $23$ and $(d+1)0$ have nonzero $z$-value.
Distinct members contain distinct such triangles.
\end{lem}
\begin{proof}
Each split cycle $F_v$ costs at least two cut edges.
A cut of size at most two must split a cycle, since $\lambda(G_0)\ge3$.
It thus splits just one cycle $F_v$ and no matching edge.
By connectivity of $G_0-v$, the other cycles lie on one side.
The opposite side has no attachment, so it is contained in $\{0,2\}$.
The chord forces both vertices to be there, costing four cut edges.

Consider a member $R$ of the family.
Both sides of its cut contain a cycle.
A three-edge cut of this kind cannot split a triangle, since moving the lone triangle vertex to the other side leaves a nontrivial cut of size at most two.
A four-edge exceptional cut lies entirely in $C$, so it cannot split a toggled triangle, of which just one edge belongs to $C$.
Consequently the cut has pattern~\eqref{pattern} also for $F$.

If only $F_v$ splits, at most one matching edge crosses.
All intact cycles lie on one side, since $G_0-v$ is bridgeless and connected.
The other side has at most one attachment.
If two cycles $F_v,F_w$ split, no matching edge crosses.
Again the intact cycles are together, by connectivity of $G_0-\{v,w\}$.
The opposite side has at most one attachment on each of its two pieces, since at most one link joins the pieces.

In either case every cycle on the side formed by these pieces is a triangle $T_v$.
Indeed, it needs a chord, and the long path between $0$ and $2$ uses at least two attachments.
Both $23$ and $(d+1)0$ cross, since $1$ already uses the sole attachment of that piece.
If this side were the complement of $R$, another member there would contain such a triangle, adjacent to $R$ at $23$.
Hence it is $R$ itself, and a negative cycle in $R$ gives the required triangle.
Both exit edges lie in $C$ and cross the exceptional cut, so neither has value zero.
\end{proof}

\begin{cor}\label{expansioncrit}
Let $C,z$ be as in Lemma~\ref{expansioncut}.
If all but at most five negative triangles $T_v$ have a zero of $z$ on $23$ or $(d+1)0$, then $3\one_C+4z$ lifts to a nowhere-zero integer $6$-flow.
\end{cor}
\begin{proof}
The lemma excludes six pairwise anticomplete exceptional shores. Apply Theorem~\ref{t:even}.
\end{proof}

\begin{lem}[Choosing the mark]\label{l:freeleaf}
Suppose $T_v$ and $F_v$ are both negative, and $F_v$ is left intact in $C$.
For any nonzero values on the external links one can choose a nonzero chord value and values on $F_v$ satisfying the ternary equations at $F_v$, with a zero on $23$ or $(d+1)0$.
\end{lem}
\begin{proof}
For each choice of the marked edge, switch the remaining path positive.
As $F_v$ is negative, the two switchings can be chosen to differ exactly on $\{0,1,2\}$.
Only the external contribution at position $1$ changes sign. Hence the two totals differ by twice a nonzero residue.
Choose a mark giving a nonzero total.
The chord is negative, since the path $012$ is positive and $T_v$ is negative.
Its two ends can cancel the total over $\F_3$.
The remaining path realizes the zero-sum residual, leaving the marked edge at zero.
\end{proof}

Let $W$ consist of the vertices of $G_0$ with no chord or with a positive triangle $T_v$, and put $K=G_0-W$.
The signs of $T_v$ and $F_v$ play different roles.
At a vertex of $K$ the chord supplies a negative loop in the marked quotient.
A negative $F_v$ also lets us postpone the entire local equation by Lemma~\ref{l:freeleaf}.

\begin{thm}[Cubic expansion theorem]\label{expansion}
Suppose $W$ is independent in $G_0$.
Let $p$ count the components of $K$ in which every replacement cycle $F_v$ is positive.
There are an even subgraph $C$ with an even number of negative edges and a ternary flow $z$ nonzero off $C$ such that every family of pairwise anticomplete exceptional shores has size at most $\max\{1,p\}$.
In particular, if $p\le5$, the expansion has a nowhere-zero integer $6$-flow.
\end{thm}
\begin{proof}
Choose a root in each component of $K$, preferring a vertex $b$ with $F_b$ negative whenever one exists.
Start with $C=F$ and toggle $T_b$ at the $p$ roots with $F_b$ positive.
At every root the resulting cycle is now negative.
At an untoggled root defer the choice of mark to Lemma~\ref{l:freeleaf}.
At a toggled root omit the mark entirely.
The negative shortened cycle spans all its rows over $\F_3$, so it too imposes no constraint on the external links in Proposition~\ref{quot}.
At every other vertex mark $23$ if the cycle is chorded and any cycle edge otherwise.

\sub{Parity}
If $C$ has an odd number of negative edges, toggle one further triangle as follows.
If some component of $K$ has at least two vertices, choose a nonroot leaf $v$ of a spanning tree of that component.
Toggle $T_v$ and keep its mark.
If every component is a singleton, choose any root $v$, reverse its toggle decision and mark $23$ there.
Such a vertex exists since $W$ is independent and $G_0$ has edges.
In either case $C$ now has even parity.
Set aside this one vertex $v$ when a correction was needed.
Every component of $K$ remaining after setting it aside still has its original root.

\sub{The equations after a toggle}
At a toggled triangle, position $1$ is isolated in $C$.
If the external contribution there is $t=\pm1$, give $01$ and $12$ contribution $t$ each at $1$.
This solves the equation since $3t=0$.
When the shortened cycle is marked, the remaining path contracts to a row.
The contributions of $01,12$ cancel in this row since $02$ was switched positive and $T_v$ is negative.
When it is unmarked, the shortened cycle has full row rank.
Thus in either case the link at $1$ is free at its other end.

\sub{Completing the quotient}
A marked, untoggled cycle contracts to one row.
Its chord, if present, gives a negative loop at a vertex of $K$ and a zero column at a vertex of $W$.
A negative loop supplies either nonzero residue, and two independently chosen nonzero contributions give any sum in $\F_3$.

First solve the row of the correction vertex $v$ if present.
When toggled, it has $d_{G_0}(v)-1\ge2$ external links other than the one at $1$.
Choose their contributions to sum to zero.
When untoggled, use all its external links and its negative loop.
Next solve the rows of $W$.
At each such vertex at most one link is already assigned by simplicity, so at least two are free.
Independence makes these choices simultaneous.

In each remaining component of $K$ root a spanning tree at its original root.
Assign all unassigned external links off these trees arbitrarily.
Work upwards, using the parent link and the negative loop to meet the residual target at each nonroot vertex.
The root imposes no condition.
Complete the isolated positions, give any zero columns nonzero values, and apply Lemma~\ref{l:freeleaf} at the deferred roots.
Proposition~\ref{quot} completes the flow on the remaining unmarked paths and negative cycles.
Each negative chord triangle has a marked exit, except possibly at one of the $p$ initially toggled roots.
Lemma~\ref{expansioncut} gives the claimed bound, and Corollary~\ref{expansioncrit} yields the lift for $p\le5$.
\end{proof}

\sub{Examples and a forest extension}
The theorem allows any attachment order and either parity of $F$.
For example, take two disjoint edges for $K$ and three independent vertices for $W$, adding every link between $W$ and $K$.
The base remains connected after any two vertex deletions, although $K$ is disconnected.

The same proof works if $G_0[W]$ is a forest and each tree receives at most one assigned link from the correction vertex.
Start each tree at the endpoint of that link, or anywhere if none, and proceed towards the leaves.
At most one link has been assigned at each vertex when it is reached.
If the correction toggles a nonroot with positive $F_v$, one can instead omit its mark and defer its row at the cost of one more possible exception, provided $p\le4$.
For instance, take $G_0=K_5$ with two chordless cycles and three positive replacement cycles with negative chord triangles.
For even $F$, toggling two triangles and omitting their marks leaves no preassigned links at the chordless vertices.

\sub{Many separated small cuts}
At every vertex use the chorded construction with $T_v$ negative.
Direct a spanning unicyclic subgraph of $G_0$ towards and around its cycle.
Use the outgoing edge at each vertex for position $1$.
No link is chosen at both ends, so all $|V(G_0)|$ negative triangles are pairwise anticomplete, each behind a cut of size three.
Here $p\le1$.

\begin{question}\label{q:pair}
Does every $3$-edge-connected flow-admissible cubic signed graph admit a pair $(C,z)$ as in Theorem~\ref{t:even} with no six pairwise anticomplete exceptional shores?
\end{question}
An unrestricted pair exists by~\cite{D}.
Reducing an integer $6$-flow gives a liftable pair, but the sufficient condition in Theorem~\ref{t:even} gives no converse bound on its exceptional shores.

\sect{Larger odd moduli}\label{more}
Let $q\ge3$ be odd. We give three sufficient conditions for strong $\Z_q$-connectivity.
They use, respectively, a bound on $\nuu$, a partition condition after switching, and a fractional packing of frame bases.
All three use the same change of variables. For a compatible $\beta$, write $x=2y-\one$ and choose $a\in\Z^E$ with
\[
                 Ba\equiv(\beta+B\one)/2\pmod q.
\]
It suffices to find $h\in Ba+qB\Z^E$ for which $By=h$ has a solution in $\{0,1\}^E$.
We apply Lemmas~\ref{l:lift} and~\ref{l:round} with $L=1$.
The total of $h$ is even when there are no half-edges.

\subsection{Packing with few anticomplete negative cycles}
\begin{thm}\label{odd}
Let $j\in\{0,1\}$. If $\nuu\le2-j$ and
\[
             |E\setminus A|\ge q(r-r(A))-j\qquad(A\subseteq E),
\]
then $G$ is strongly $\Z_q$-connected.
\end{thm}
\begin{proof}
Induct on the number of columns. In a component with half-edges we require instead that at most $1-j$ pairwise anticomplete negative cycles avoid all \emph{sites}, the vertices incident with half-edges.
The rank inequalities pass to each component by including all other components in $A$.
Work in one connected component, discard zero columns and assume at least one column remains.

\sub{Reduction to a flat}
Choose a minimal nonempty flat $F$ with $m=|F|\ge qs-j$, where $s=r(F)$.
A flat contains every column in its real span, and $E$ qualifies.
Taking closures shows that a sublist of $F$ of rank $0<i<s$ has at most $qi-j-1$ columns.
Thus $F$ has only one component with edges, since otherwise summing over components gives a contradiction.
Also $qi-j-1<(m/s)i$, so $F$ satisfies \eqref{strict}.

Write $U$ for the vertices of this component. The quotient by $F$ inherits the rank inequalities by testing $F\cup A$.
We check the cycle conditions on both the restriction and the quotient.
If $F$ is balanced without half-edges, switch it positive and identify $U$.
In an anticomplete family at most one cycle meets the new vertex. Lift it through a spanning tree of $F$.
No other member is adjacent to $U$, and a family avoiding sites still avoids them.

Otherwise $F$ spans all rows on $U$, so flatness includes every internal edge and every half-edge there.
Thus the restriction preserves adjacencies and sites.
In the quotient delete the rows of $U$. Each remaining component has a half-edge.
Cycles avoiding sites there avoid the original sites and have no links to $U$.
If the original graph had no half-edge, a negative cycle in $F$ can be added to any such anticomplete family, giving the required decrease by one.
These quotient operations are valid modulo $q$ by the tree argument in Section~\ref{sec:intro}.
Induction and Lemma~\ref{l:contract} leave only a compatible target on $F$.

\sub{Rounding on the flat}
Choose the switching and the generic vector $w$ as below.
On $F$, Lemma~\ref{l:lift} gives $BX=h$ with $|X_e-1/2|\le qs/(2m)$.
Suppose that rounding fails and take $\eta,R_1,\ldots,R_\ell$ from Lemma~\ref{l:round}.

If $m=qs-1$, then $j=1$ and \eqref{slack} gives
\[
      D(\eta)\ge-\frac1{2m}\sum_e |d_e|\ge-1 .
\]
The last inequality is strict if there is a half-edge or some $d_e=0$.
With half-edges we have $\ell=0$, contradicting \eqref{obstr}.
Without them $\ell\le1$, and equality $\ell=1$ forces $d_e=0$ on an internal edge of $R_1$.
Again \eqref{obstr} is impossible.

If $m\ge qs$, then $D(\eta)\ge0$.
By the cycle bounds, \eqref{obstr} requires $D(\eta)=0$ and either two unbalanced odd zero components or, with half-edges, one avoiding all sites.
At zero slack, every $d_e\ne0$ has the sign of $b_e^\tr w$ by \eqref{slack} and the equality rule of Lemma~\ref{l:lift}.

\sub{Choosing the weights}
We show that this sign condition alone excludes the required components.
Switch a rooted spanning tree positive and choose distinct positive weights $w_v$ increasing away from its root.
Then $\eta$ is nondecreasing on every path from the root.
With half-edges, root the tree at a site. Its half-edge forces $\eta$ to be nonnegative there, so every zero is connected to the site by a zero path.

Without half-edges we need only consider a graph containing two vertex-disjoint negative cycles.
Choose a negative cycle $D_0$ and a component $H$ of $F-V(D_0)$ maximizing $|V(H)|$ over all choices.
Let $v\in V(D_0)$ have a neighbour in $H$.
Outside $V(H)\cup\{v\}$ the graph is balanced, since a negative cycle there would leave $H$ and $v$ in one larger component.
Build the tree along $D_0$ from a root $u$ to $v$, omitting the closing edge $vu$, and attach a spanning tree of $H$ through $v$ before extending to the remaining vertices.
For a loop take $u=v$.
If $\eta_u\ge0$, every zero is joined to $u$ by a path of zeros.
If $\eta_u=-1$, the negative closing edge forces $\eta_u+\eta_v\ge0$, whence $\eta_v=1$ and all of $H$ has value one.
All zeros then lie in the balanced remainder. Neither case allows two unbalanced zero components.
\end{proof}

By Proposition~\ref{cuttest}, for $\lambda\ge2q$ the full packing follows from $\ep\ge q$, and \Pq q follows from $\ep\ge q-1$.
The latter implication still holds at $\lambda\ge2q-1$ if at most three balanced $(2q-1)$-shores are pairwise disjoint, by the parity argument of Corollary~\ref{fivecut}.

\subsection{A partition condition for small frustration}
The next argument refines the positive-subgraph step of~\cite[Theorem~23]{J}.
Write $e_G(\mathcal P)$ for the number of links crossing a partition $\mathcal P$ into $p$ nonempty parts.

\begin{lem}\label{l:twoShort}
An ordinary graph is strongly $\Z_q$-connected if $\lambda\ge q-1$ and
$e_G(\mathcal P)\ge q(p-1)-2$ for every partition with $p\ge3$.
\end{lem}
\begin{proof}
In a counterexample of minimum order, discard loops. No connected subgraph on at least two vertices can be strongly $\Z_q$-connected.
Indeed its contraction preserves the cut and partition bounds, and Lemma~\ref{l:contract} lifts solutions.
Thus multiplicity is at most $q-2$, since $q-1$ parallel links suffice for every zero-sum target.
There are at least three vertices by the cut bound.

Choose a smallest set of $s+1\ge3$ vertices inducing $m\ge qs-2$ edges, possible by the singleton partition.
Its graph is connected, since otherwise its components give at most $q(s-1)$ edges.
It satisfies \eqref{strict} with $\rho=m/s$. A proper sublist of full rank already has smaller density.
Indeed a component of smaller positive rank $i$ has density at most $q-2$ for $i=1$ and $q-3/i$ for $i\ge2$, both strictly below $\rho$.

For any zero-sum target on this graph choose $w$ with distinct entries increasing along a path of length two.
Lemma~\ref{l:lift} gives $-1/m\le X_e\le1+1/m$.
For every indicator $\eta=\one_U$, the integral slack satisfies $D(\eta)\ge-d(U)/m\ge-1$.
Equality at $-1$ requires all edges to cross and each term to attain its lower bound.
By the equality rule $\eta$ would increase strictly twice along the path, which is impossible.
Hence all indicator slacks are nonnegative.
For disjoint $S,T$, ordinary incidence columns give
\[
 D(\one_T-\one_S)=D(\one_T)+D(\one_{V\setminus S}).
\]
Thus Lemma~\ref{l:round} gives the desired rounding since there are no unbalanced components.
This contradicts minimality.
\end{proof}
The minimum cut condition is necessary, since a cut of size at most $q-2$ offers at most $q-1$ totals.

\begin{thm}\label{t:smallOdd}
Let $\lambda\ge2q-3$ and $f=\ep(G)\ge q-1$.
If $e_G(\mathcal P)\ge q(p-1)+f-2$ for all $p\ge3$, every boundary modulo $q$ is realized by signs.
\end{thm}
\begin{proof}
Switch to $f$ negative edges. At least half of each cut is positive by minimality, so the positive graph has minimum cut at least $q-1$.
It loses at most $f$ links from any partition and satisfies Lemma~\ref{l:twoShort}.
Orienting $i$ negative edges outwards and the rest inwards gives total $4i-2f$, which runs through all residues for $0\le i<q$.
Match the prescribed total and solve the residual zero-sum problem on the positive graph.
\end{proof}

For $\lambda\ge2q-1$, let $h$ be the maximum number of disjoint $(2q-1)$-shores of either balance.
Summing the cuts gives $e_G(\mathcal P)\ge qp-\lfloor h/2\rfloor$.
Thus $q-1\le f\le q+2-\lfloor h/2\rfloor$ suffices.
At $\lambda\ge2q+1$ we have $e_G(\mathcal P)\ge qp+2$ for $p\ge3$, allowing $f\le q+4$.

\sub{Packing and matchings}
For each odd $q\ge3$, Lai and Yan~\cite[Theorem~1.2]{LY}, with $t=q$ and $r=2q$, give a $2q$-regular, $2q$-edge-connected graph with fewer than $q$ disjoint perfect matchings.
Pack $q$ spanning trees by~\cite{NW61,T61} and sign the $q$ remaining edges negative, keeping the trees positive.
Adding one negative edge to each tree gives $q$ disjoint frame bases.
The frustration is exactly $q$ since the $q$ disjoint negative fundamental cycles each require a negative edge in any switching.
Theorem~\ref{t:smallOdd} gives strong $\Z_q$-connectivity even though the corresponding perfect matchings cannot be packed.

\subsection{Fractional packings and unbalanced shores}
A fractional packing of value $t$ assigns nonnegative weights of sum $t$ to frame bases, with total weight at most one through each edge.
Its existence is equivalent to
\begin{equation}\label{eq:fracPack}
             |E\setminus A|\ge t(r-r(A))\qquad(A\subseteq E).
\end{equation}
Indeed each basis uses at least $r-r(A)$ edges outside $A$.
Conversely, the largest $t$ allowed by the inequalities is rational when $r>0$.
Clear denominators by duplicating columns, apply matroid union~\cite{E}, then project and scale the weights.
The rank-zero case is immediate.

\begin{prop}\label{p:fracShore}
Suppose $G$ is connected and satisfies \eqref{eq:fracPack} for some $t>q$.
Put $\gamma=(1-q/t)/2$.
If strong $\Z_q$-connectivity fails, there are pairwise anticomplete connected unbalanced shores $R_i$ with
\[
                \sum_i \bigl(1-\gamma d(R_i)\bigr)\ge2.
\]
\end{prop}
\begin{proof}
We first show that for any $a\in\R^E$ there is an $X$ with
\[
       BX\in Ba+qB\Z^E,\qquad |X_e-1/2|\le q/(2t).
\]
Induct on the number of columns, allowing half-edges. Set zero columns to $1/2$ and discard them.
If any columns remain, choose a minimal nonempty $F$ with $|F|\ge t r(F)$.
Then $F$ satisfies \eqref{strict}, and the quotient by its span inherits \eqref{eq:fracPack} by testing $F\cup A$.
For $S=E\setminus F$, induction in the quotient gives $X_S$ within the stated bounds and $z_S\in\Z^S$ such that
\[
                Ba+B_S(qz_S-X_S)=B_F a'_F
\]
for some real $a'_F$.
Lemma~\ref{l:lift} on $F$ with this translate supplies $X_F$ within the same bounds and $B_F X_F\in B_Fa'_F+qB_F\Z^F$.
Adding proves the assertion.

For a missing boundary take the integral $a$ from the start of the section.
Then $\gamma\le X_e\le1-\gamma$ and Lemma~\ref{l:round} gives
$\gamma\sum_i d(R_i)\le D(\eta)\le\ell-2$.
The $\ell\ge2$ odd zero components give the required shores.
\end{proof}

\begin{cor}\label{c:oddHigh}
Suppose $\lambda\ge2q+1$ and $\ep\ge q-1$.
If some boundary cannot be realized by signs, then $\ep\ge q+5$ and there are at least five pairwise anticomplete connected unbalanced shores with cuts of size less than $4q+2$.
In particular $\nuu\le4$ suffices for strong $\Z_q$-connectivity.
\end{cor}
\begin{proof}
The frustration bound follows from Theorem~\ref{t:smallOdd}.
Put $k=2q+1$. Contract any balanced $k$-shore $X$ of order at least two after switching it positive.
Each partition of $X$ into $p\ge2$ parts has at least $(pk-k)/2$ internal crossing links, by summing the cuts and subtracting $d(X)$.
Thus $G[X]$ packs $q$ spanning trees and is strongly $\Z_q$-connected~\cite[Theorem~8]{J}.
Failure passes to the quotient by Lemma~\ref{l:contract}.
Connectivity and frustration cannot decrease.
The shores in the conclusion lift by expanding the contracted vertex, preserving their cut sizes, unbalance and anticompleteness.
Repeat until no such shore remains, discarding positive loops.

Now \eqref{eq:fracPack} holds for $t=k/2$.
Indeed the rank loss is the number of balanced components of $(V,A)$.
A spanning balanced component costs at least $\ep>t$ deletions.
Otherwise sum the cuts of the balanced components and divide by two.
Equality for positive rank loss requires these components to partition $V$, each inducing a balanced $k$-shore, since there can be neither a cut from their union to its complement nor an internal deletion.
Hence all are singletons and $A=\varnothing$.

If all inequalities with positive rank loss are strict, increase $t$ slightly.
In Proposition~\ref{p:fracShore} each term is then strictly below $1/2$ and is nonpositive for cuts of size at least $2k$.
Otherwise $|E|=tr$ and the strict inequalities for nonempty proper $A$ give \eqref{strict}.
Apply Lemma~\ref{l:lift} directly with the switching and weights in the proof of Theorem~\ref{odd}.
Here $\gamma=1/(2k)$, and in fact $D(\eta)>\gamma\sum_i d(R_i)$.
Equality would force every nonzero $d_e$ to occur on a counted cut and the corresponding coordinate to attain its extreme in \eqref{margin}.
Thus each nonzero $d_e$ would have the sign of $b_e^\tr w$. The rooted tree argument in Theorem~\ref{odd} excludes two unbalanced zero components under precisely this sign condition, whereas \eqref{obstr} requires at least two.
Thus the sum in Proposition~\ref{p:fracShore} is strictly greater than two, and each term is at most $1/2$.
In both cases at least five terms must be positive.
\end{proof}

The same argument recovers the bound $\lambda\ge2q+2$, $\ep\ge q-1$ without any cycle restriction~\cite[Theorem~23]{J}.
Indeed for $\ep\ge q+1$ the cut count gives \eqref{eq:fracPack} with $t=q+1$, so every summand in Proposition~\ref{p:fracShore} is nonpositive.
For $\ep=q-1,q$ use Theorem~\ref{t:smallOdd}.
\par\Needspace{10\baselineskip}
For $q=5$ the following conditions each give every boundary by signs.
\begin{center}\small
\begin{tabularx}{\linewidth}{@{}llY@{}}
\toprule
Connectivity & Frustration $f$ & Further condition\\
\midrule
$\lambda\ge9$ & $4,5,6,7$ & At most $7,5,3,1$ disjoint nine-shores, respectively\\
$\lambda\ge10$ & $4\le f\le7$ & None\\
$\lambda\ge11$ & $4\le f\le9$ & None\\
$\lambda\ge11$ & $f\ge10$ & At most four pairwise anticomplete connected unbalanced shores $R$ with $d(R)<22$\\
\bottomrule
\end{tabularx}
\end{center}

\subsection{Circular flows}
A circular $r_0$-flow, for a real $r_0\ge2$, is a real vector $x$ satisfying $Bx=0$ and $1\le|x_e|\le r_0-1$ on every edge.
The \emph{circular flow number} is the infimum of the feasible $r_0$~\cite{RZ}.
For $q=2p+1$, a zero-boundary orientation of a bridgeless signed graph gives a nowhere-zero modular $q$-flow with residues $\pm p$, on multiplying by $p$.
By~\cite[Theorem~A]{HLLSZ} or Corollary~\ref{c:known}(ii) it lifts to an integer flow of magnitudes $p,p+1$.
Division by $p$ gives a circular $(2+1/p)$-flow.
For related bounds on highly connected signed graphs see~\cite{Zhu,LMTZ,J}.

\subsection{Two-element lists over prime fields}
Let $p$ be an odd prime and put $t=2(p-1)$.
We claim that if $\lambda\ge2t$ and $\ep\ge p-1$, then arbitrary two-element lists on the edges suffice for every boundary over $\F_p$.
We use the additive basis theorem~\cite[Theorem~1.1]{K}, also proved by Zhou~\cite{Zhou} and announced by Lowen and Zhu~\cite{LZ}.
It says, in the form needed here, that the subset sums of a union of $2(p-1)$ labelled bases fill the space.

If $\ep\ge t$, Proposition~\ref{cuttest} gives $t$ disjoint frame bases.
Fix arbitrary allowed values elsewhere.
Write each remaining list as $\{a_e,a_e+d_e\}$, with $d_e\ne0$.
Subtract the contribution of the $a_e$ and rescale each column by $d_e$.
The resulting columns still form $t$ bases, and the additive basis theorem supplies the required subset sum.

If $p-1\le\ep<t$, switch to exactly $\ep$ negative edges.
Every partition into $k\ge2$ parts retains at least $tk-\ep\ge t(k-1)$ positive crossing links.
The positive subgraph therefore contains $t$ edge-disjoint spanning trees~\cite{NW61,T61}.
Each negative edge offers two distinct contributions to the total, since its column sum is $\pm2$.
Adding a two-element set enlarges every nonempty proper sumset in $\F_p$, as no such set is invariant under a nonzero translation.
Thus $p-1$ negative edges suffice to attain every total.
Use the positive spanning trees to solve the remaining zero-sum target as above.
In particular, taking lists $\{\pm a_e\}$ with $a_e\ne0$ gives the linear bound requested in~\cite[Conjecture~34]{LHL}.

\clearpage
\appendix
\begingroup\small\setlength{\parskip}{1.2pt}\setlength{\abovedisplayskip}{4pt}\setlength{\belowdisplayskip}{4pt}
\sect{Verification of the five-regular case}\label{checks}
For Theorem~\ref{t:odd} it remains to test $5$-edge-connected loopless $5$-regular graphs of orders $8,10,12$, with multiplicity at most two and opposite signs on doubled pairs. We seek a nowhere-zero ternary flow for each signing with $\ep\ne1$.

\sub{One marked end per vertex}
A ternary flow with nonzero entries gives a bidirection whose five ends at each vertex contribute four signs of one kind and one of the other. Switch each vertex to make its majority positive and mark its unique negative end. A link is then positive precisely when exactly one end is marked. Conversely, one mark per vertex defines such a flow for the resulting signing and hence for every switching of it.

Let $D$ be the simple graph of doubled pairs and $S$ the graph of single links, both on the full vertex set. Exactly one of the four ends of each doubled pair must be marked. Indeed the two links together have an odd number of marks and there are at most two. Orient the pair towards the vertex using its mark. Since $D$ has maximum degree two, a cycle component uses every mark, and a path component, including an isolated vertex, leaves exactly one mark for $S$. The free vertex can be chosen arbitrarily by orienting the path away from it. For any fixed switching on $S$ that realizes the single-link marks, the marked end of each doubled pair can be put on its positive link. Thus the two links in such a pair need not be distinguished in the computation.

\sub{Representing switching classes}
Fix a spanning forest of $S$. For each single link $e$ let $z_e$ be the binary vector indicating the fundamental cycles containing $e$. The sum of $z_e$ over the positive links determines the switching class on $S$, since the orthogonal complement of the binary cycle space is the cut space. The number of coordinates is $b=|E(S)|-|V|+c(S)$, where $c(S)$ counts components including isolates. It is at most $30-12+1=19$ for the orders considered.

Start with $A=\{0\}\subseteq\F_2^b$. For each path component $P$ of $D$ in turn replace
\[
             A\ \longleftarrow\
             \bigcup_{v\in V(P)}\ \bigcup_{e\in\delta_S(v)}(A+z_e).
\]
By induction this gives exactly the class sums obtainable from the marks chosen so far. An edge marked at both ends contributes twice and cancels. Thus the final set is precisely the set of classes admitting a flow.

Put $w=\sum_{e\in E(S)}z_e$. If $D$ has no edges, the classes with a representative having one negative edge are $w+z_e$ for $e\in E(S)$. If $D$ has one edge, the only such class is $w$. With more doubled pairs there is none. Adjoin these classes to $A$. If a vector is still missing, flag the graph and search for a cut of size below five by testing shores avoiding a fixed vertex.

\sub{Enumeration and checks}
Suppressing multiplicities gives a connected simple graph of minimum degree at least three and maximum degree at most five. Using nauty~2.8.8~\cite{nauty}, we generate these graphs up to isomorphism with \texttt{geng} and restore multiplicities one or two with \texttt{multig}, imposing degree five. Class counts sum $2^b$ before exclusions. Orders four and six are checks.
\begin{center}
\small
\begin{tabular}{@{}rrrrr@{}}
\toprule
Order & Multigraphs & Classes on $S$ & Flagged & Flagged with $\lambda\ge5$\\
\midrule
4 & 1 & 1 & 0 & 0\\
6 & 13 & $1\,142$ & 0 & 0\\
8 & 459 & $59\,802$ & 0 & 0\\
10 & $60\,131$ & $27\,175\,454$ & 0 & 0\\
12 & $17\,545\,092$ & $48\,648\,930\,611$ & 11 & 0\\
\bottomrule
\end{tabular}
\end{center}
The verifier \texttt{odd\_flow.cpp} and its logs are in \texttt{anc/ai-provenance/}. Direct cut sums on the eleven recorded inputs give edge-connectivity one in five cases and two in six. Run \texttt{python3 reproduce.py witnesses} to verify these exclusions. The independent \texttt{check\_separate.py} keeps both links of each pair distinct, chooses marks vertex by vertex and eliminates the cut space. It checks every input through order eight and eighteen samples each at orders ten and twelve. See \texttt{README.txt} for the full run and supplementary tests.
\par\endgroup

\section*{\texorpdfstring{\color{ink}AI disclosure}{AI disclosure}}
\addcontentsline{toc}{section}{AI disclosure}
The author used Astra 6.3 to assist in preparing the manuscript. The author has verified all results, proofs and references and takes full responsibility for the content of the paper.

\end{document}